\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array,hyperref,enumitem,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{lmodern}\pdfmapfile{=lm-rm.map}\pdfmapfile{+lm-ts1.map}\pdfmapfile{+lm-math.map}\pdfmapfile{+symbols.map}\pdfmapfile{+euler.map}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,pdftitle={Geometric descent, Meridians and unbounded families of Markov numbers},pdfauthor={Elleard Felix Webster Heffern}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newcommand{\M}[2]{M_{\frac{#1}{#2}}}

\newcommand{\Z}{\mathbb Z}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\figpage}[4]{\clearpage\begin{figure}[p]\centering\includegraphics[width=\linewidth,height=#1\textheight,keepaspectratio]{#2}\caption{#3} \label{#4}\end{figure}\clearpage}
\newcommand{\addedfig}[3]{\clearpage\begin{figure}[p]\centering\includegraphics[width=\linewidth,height=.80\textheight,keepaspectratio]{figures/#1}\caption{#2}\label{#3}\end{figure}\clearpage}
\setlist{nosep}
\title{Geometric descent, Meridians, and unbounded families of Markov numbers}
\author{Elleard Felix Webster Heffern\\\small Independent researcher\\\small ORCID 0009-0000-8831-0289}
\date{30 December 2026 -- preprint v1}
\begin{document}
\maketitle
\begin{center}\itshape for Tian, Mom, and Dad
\end{center}
\begin{abstract}
Reversing geometric descent on the real catenaries of the Markov equation gives the Kepler Markov number tree. Its alternating colored corridors, called Meridians, admit continuous Laurent-polynomial readings, homogeneous integer recurrences, and explicit modular periods; their exponential growth is governed by the Farey degree of the helm. We develop comparisons of independently varying long runs on actual insertion frames using leading algebraic terms and explicit bounds for logarithmic forms. We prove collision exclusions at arbitrary heights using catenaries with bounded host Markov numbers, and exact ternary isometries and quadratic normal forms for specified word and initial-run families. Kepler return quotients recover the physical origin from a single residue modulo the odd part of the host; all odd primes admit exact local counting laws, joined with period-compatible CRT. Integer traces force quadratic spacing of successive shared red readings and cubic spacing of raw readings. In an exact application, 326 punctured red-return families are pairwise disjoint at arbitrary continuation lengths; 52,089 of their 52,975 full-family pairs already have empty multi-prime residue intersections. We distinguish unbounded internal distinctness, all-direction uniqueness of specified finite regions, and the global initial segment. The concluding certificate covers the entire high mesh through $\ln Q_M\le 2^{460}$, yielding more than $1.6017519852972404\times10^{276}$ initial distinct labels, with every mesh product recertified in a separately implemented exact arithmetic audit. The companion article treats the independent fluctuation and distinct-count arithmetic. General unicity remains unresolved.
\end{abstract}

\noindent\textbf{Motivation.} The recent work on eventual unicity gives a particular significance to extending the initial verification. Doan~\cite{Doan} gave an explicit upper threshold for any repeated maximum, initiating a complementary approach to finite verification. Subsequent improvements by Tang~\cite{TangUpper}, Fang and Tang~\cite{FangTangUpper}, and finally Fang, Li, Liao, Lu and Tang give, in the latest preprint version consulted here, the reported upper bound $M<2^{2^{8987}}$ for any collision~\cite[Theorem 1.1]{Fang}. Raising a rigorously verified lower threshold thus narrows the finite interval in which a collision could remain, rather than merely confirming further examples of the conjecture. The present lower-bound theorem does not rely on the upper-bound theorem, whose independent verification is outside the scope of this article.

\clearpage
\section*{Methodology and scope of computation}
\addcontentsline{toc}{section}{Methodology and scope of computation}
The author's previous investigations developed geometric descent, the Kepler arrangement, Meridian corridors, and the widening-factor approach to numerical verification. This article develops those ideas into the constructions and comparisons in Sections 1--5 and the complete high-mesh finite result in Section 6. The author directed the research questions, choice and ordering of constructions, notation, and figure and manuscript revisions.

OpenAI ChatGPT and Codex were used extensively as research assistants, including literature searches, developing and testing candidate arguments, formulating and checking theorems, programming exact-arithmetic certificates, producing numerical data and figures, organising the manuscript and drafting its text. The later verifier work used GPT-6.3 Astra in ChatGPT Work; earlier research used GPT-6-series Astra sessions, including GPT-6.2 and GPT-6.3 where recorded. Not every historical session retains an independently identifiable model version. These tools were not treated as mathematical authorities. Their proposed proofs and programs require checking against the indicated definitions, inequalities, finite hypotheses and exact certificate predicates. No AI tool is listed as an author.

The finite ladder and all-direction regional calculations in Sections 3--5 use the documented production certificates and their separately reported partial independent arithmetic audits. Section 6 uses a complete independently implemented acceptance replay at the final common height: it regenerates the Farey subdivision, brackets and rounds logarithms with directed MPFR arithmetic, checks the lattice membership and volume/projection predicates with GMP integer arithmetic, checks exhaustion of the product domain, and independently evaluates the primitive-point count. Numerical reduction proposes candidate lattice bases but does not certify the inequalities. The replay reused some numerical proposal routines and the execution environment. No proof assistant or Lean formalisation was used to certify this article, and an arithmetic replay is not independent human peer review. The theorem in Section 6 does not depend on the earlier unreplayed pair decisions or on the reported eventual-uniqueness theorem.

The accompanying reproducibility materials comprise source code, exact selection data, computational ledgers and receipt/checksum manifests, and instructions for reproducing the stated computations. See the accompanying supplement README for a distinction between the archived proofs and checks, earlier historical evidence, and supplementary examples. The separate counting manuscript is not included in this deposit; only the tests underlying results actually used here are included. The author has confirmed personal understanding and checking of the mathematical content. Independent human peer review has not yet taken place.

\setcounter{tocdepth}{2}\clearpage\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup
\clearpage
\section{Geometric descent and the discovery of Meridians}
\subsection{Geometric descent: two contacts on one curve}
The classical Markov equation is
\begin{equation}
 a^2+b^2+M^2=3abM,\qquad 0<a\le b\le M.
 \label{markov}
\end{equation}
Its positive integral solutions are generated from $(1,1,1)$ by replacing one entry by three times the product of the other two minus the replaced entry. We call this a Vieta mutation. Sorting the entries after mutation gives the usual rooted tree of triples, with a unique decreasing move except at the smallest two triples. Indeed the quadratic in the greatest entry $z$ has value $u^2+(2-3u)v^2\le0$ at $v$ for $1\le u\le v\le z$; apart from the seed equalities the other root is positive and less than $v$. Repeated descent terminates since the maximum decreases. It follows that every sorted triple appears at precisely one site. This does not imply that its maximum is unique among all sites: that is Frobenius's conjecture \cite{Markoff,Frobenius,Aigner}.

The geometric construction starts from a real parameter $M>2/3$ and a marked horizontal unit interval on one catenary. Define
\begin{align}
 T_M&=3M/2,\qquad R_M=\sqrt{T_M^2-1},\quad Q_M=T_M+R_M,\label{qdef}\\
 \psi_M(x)&=Q_M^x+Q_M^{-x},\qquad \omega_M(x)=Q_M^x-Q_M^{-x},\\
 f_M(x)&=\frac{M}{2R_M}\psi_M(x)=\frac{M}{R_M}\cosh(x\log Q_M),\label{fdef}\\
 g_M(x)&=\frac{M}{2R_M}\omega_M(x)=\frac{M}{R_M}\sinh(x\log Q_M).
\end{align}
The curve is even, with minimum at zero and a horizontal scale set by $M$. Mark the right and left heights $A=f_M(c)$ and $B=f_M(c-1)$, respectively, with $0\le c<1$. If these contacts come from $(a,b,M)$ with $a<b<M$, the smaller reading is on the right and the phase is
\begin{equation}
 c=\frac{\log((Q_Ma-b)/M)}{\log Q_M},\qquad 0<c<\tfrac12.
\end{equation}
For example, $M=5$ with parents $1,2$ has $c\simeq0.3515148046$. The values $a,b$ correspond to $f_5(c)$ and $f_5(c-1)$, respectively. The defining formula gives the identity
\begin{equation}
 (Q_M f_M(x)-f_M(x-1))(f_M(x-1)-Q_M^{-1}f_M(x))=M^2.
\end{equation}
Expanding, and using $Q_M+Q_M^{-1}=3M$, proves \eqref{markov} for the two contacts at every real input. In particular the catenary is not a numerical fit to a sequence of integer points. It produces those points from an exact real identity. Adding or subtracting one unit translates along the same curve:
\begin{equation}
 f_M(x+1)+f_M(x-1)=3M f_M(x).
 \label{frecur}
\end{equation}
For the integer triple $(1,2,5)$ this gives the bilateral row
\begin{equation}
 \ldots,6466,433,29,2,1,13,194,2897,\ldots,
\end{equation}
with the original $5$ fixed between every adjacent pair of heights.
\clearpage
\subsection{Widen the catenary, then walk toward its minimum}
Keep the two contact heights $A,B$ one unit apart and seek a strictly wider compatible catenary. The only alternative parameter follows by treating the Markov equation as a quadratic in the current parameter $h$:
\begin{equation}
 K=3AB-h=\frac{A^2+B^2}{h}.\label{switch}
\end{equation}
If $K\ge h$, return $(H,\phi)=(h,c)$. Otherwise replace $h$ by $K$ and recover the new right coordinate
\begin{equation}
 v=\frac{\log((Q_KA-B)/K)}{\log Q_K},
 \qquad f_K(v)=A,\quad f_K(v-1)=B.
\end{equation}
Translate the unit interval by $-\lfloor v\rfloor$ integer steps; the new contact phase is $c=v-\lfloor v\rfloor$. If the edge was outside the interval $[-1,1)$ this moves the edge toward the minimum of the fitted catenary. Apply \eqref{switch} again. This is geometric descent. Its two types of move are genuinely different: a switch holds the heights and changes the curve; a translation holds the curve and changes the heights.

On positive integral triples the process stops, since each accepted switch decreases the positive integer parameter and the translation takes finitely many steps. At termination the contact interval straddles zero and neither a contact mutation nor a parameter mutation decreases the maximum. The quadratic argument above now forces $(1,1,1)$. Conversely, if a real input terminates at that triple, reversing the recorded unit moves and switches preserves positivity and integrality of the triples, proving that the initial input was integral.

For the worked descent in Figure~\ref{fig:descentfit}, begin at $h=7,453,378$ with contacts $169$ and $14,701$. First switch to $29$, then take two steps to contact heights $2,5$. Switch to $1$, then take two steps to $1,1$. In particular, the two changes of parameter are
\begin{equation}
 3(14,701)(169)-7,453,378=29,\qquad
 3(2)(5)-29=1.
\end{equation}
The end phase is $1/2$ and the two original heights are recovered by inversion.

The real version also terminates for $M\ge1$. Put $\eta=M/R_M>2/3$. During accepted switches each contact is at least $\eta$, since $h/R_h$ decreases with $h$; viewing either contact as the parameter shows $K\ge\eta$. Write $a=\min(A,B)$ and $b=\max(A,B)$. If $K\ge b$, the fitted contacts are below $f_K(1)$ and the next accepted switch is impossible. Otherwise
\begin{equation}
 h/K>h/b=3a-K/b>3\eta-1>1.
\end{equation}
Every nonfinal switch decreases $h$ by a uniform factor while retaining the lower bound. For $2/3<M<1$ the initial switch is not accepted. The output $(H,\phi)$ can vary for real input; its integral closure is characterized by $(H,\phi)=(1,1/2)$.

Figure~\ref{fig:descentmap} records the results of this descent as the initial inputs vary. In the $(\log_{10} M,c)$ diagram the distinguished curves with $H=1$ give A1 Meridians. In the $(\log_{10}b,c)$ diagram one recovers the rising-branch $M$ from $b=f_M(1-c)$, then repeats the same descent. The two lifts of a triple $(u,v,b)$ with $u<v$, namely $(u,b,3ub-v)$ and $(v,b,3vb-u)$, give the AB and AA Meridians. This supplies a geometric identification of the three families before assigning edge colors. Paths joining the integral sites along these curves and along the half-phase connectors reveal the new tree.
\figpage{.81}{figures/descent_fit.pdf}{The original geometric-descent construction: the unit contact interval changes curve twice and translates twice at each new curve. The dark-blue portion marks the target interval. The plotted heights are logarithmic. Reproduced from the author's earlier manuscript.}{fig:descentfit}
\figpage{.86}{figures/geometric_descent_v8.pdf}{The original geometric descent maps. A: the $(M,c)$ field reveals A1 Meridians. B: the $(b,c)$ field identifies the AA and AB lifts by the parent label. C: half-phase connectors reveal the Kepler adjacency. This rendering is a map of the real construction, not a separate proof of the unicity conjecture.}{fig:descentmap}
\subsection{Meridian identification by a reflected Vieta sequence}
Start at the seed family and vary the real parameter $x$:
\begin{align}
 a(x)&=f_1(x+\tfrac12),\qquad b(x)=f_1(x-\tfrac12),\\
 H(x)&=3a(x)b(x)-1.
\end{align}
For every $x$ these form Markov contact data. At an integer phase they give the initial source triple. Hold the source label $H$ fixed while generating the companion sequence
\begin{equation}
 u_0=a,\qquad u_1=b,\qquad u_{j+1}=3Hu_j-u_{j-1}\quad(j\in\Z).
\end{equation}
The adjacent pair $(u_j,u_{j+1})$ is on its catenary. Reflecting its fixed entry $H$ through the opposite Vieta move gives
\begin{equation}
 N_j=3u_j u_{j+1}-H.\label{reflect}
\end{equation}
The zeroth reflection is $N_0=3ab-H$. Holding the reflected index fixed while varying the source phase gives a Meridian. For the first nonzero index,
\begin{equation}
 N_1(x)=3b(x)(3H(x)b(x)-a(x))-H(x).
\end{equation}
Table~\ref{tab:phases} follows the constructive process before passing to a general formula.
\begin{table}[h]\centering
\caption{Four phases of the first A1 construction.}\label{tab:phases}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{rrrrl}\toprule
$x$ & $(a,b,H)$ & $u_2$ & $N_1$ & New triple\\\midrule
$-1$ & $(1,2,5)$ & 29 & 169 & $(2,29,169)$\\
0 & $(1,1,2)$ & 5 & 13 & $(1,5,13)$\\
1 & $(2,1,5)$ & 13 & 34 & $(1,13,34)$\\
2 & $(5,2,29)$ & 169 & 985 & $(2,169,985)$\\\bottomrule
\end{tabular}
\end{table}
\begin{figure}[h]\centering
\includegraphics[width=.96\linewidth]{figures/v111_A1_Vieta_reflection_fan.pdf}
\caption{Original Vieta reflection fan. The blue triangles keep $H$ fixed; opposite orange entries are selected by \eqref{reflect}. The same local calculation can be read in the tree of triples. Adapted from the author's Meridians work \cite{HeffernMer}.}
\end{figure}
\subsection{From a cosh sum to an exact linearized recurrence}
Use signed primitive columns $(p,q)^\top$, identifying simultaneous negation and the six choices obtained by permuting the three seed directions. The recursion $v(u+\mathbf v)=3v(u)v(\mathbf v)-v(u-\mathbf v)$ is interpreted with $v(\cdot)$ the label reading and $u,\mathbf v$ primitive neighboring columns of determinant $\pm1$; the initial labels on $(1,0),(0,1),(1,-1)$ are all one. In a signed coordinate system a Meridian is a line $(a+kd,d)$, with $d>0$ and $k$ an integer edge index. Chapter 2 proves this correspondence for each of the three colors.

In the following construction the row with $d=1$ is the Fibonacci arm, with
\begin{equation}
 G(x)=\frac{2}{\sqrt5}\cosh((x+\tfrac12)\log Q_1),
 \qquad G(k)=F_{2k+1}.
\end{equation}
For fixed integers $a,d$, write $j=\lfloor a/d\rfloor$, $r=a-jd$. Let
\begin{equation}
 C=\frac{1}{\sqrt5}\begin{pmatrix}3&2\\2&3\end{pmatrix},
 \qquad H(t)=\begin{pmatrix}Q_1^t&0\\0&Q_1^{-t}\end{pmatrix}.
\end{equation}
Define $P_{d-r,r}(U,V)$ by concatenating matrix words along mediant insertion, with single factors $U,V$ at the two endpoint multiplicities. For coprime $a,d$, the multiplicities $(d-r,r)$ are coprime, so the product is obtained at a finite insertion. The real reading is
\begin{equation}
 \mathcal M_{a,d}(x)=\tfrac13\tr P_{d-r,r}
 \bigl(CH(j+x+\tfrac12),CH(j+x+\tfrac32)\bigr).
 \label{mertrace}
\end{equation}
The two initial matrices have determinant one and their traces divided by three are the degree-one Fibonacci readings. Their relative matrix has trace $3$. Applying $\tr UV=\tr U\tr V-\tr(U^{-1}V)$ and its two child versions proves inductively that the trace reads the Markov label at the actual mediant; at integer $k$ this is $v(a+kd,d)$.

Expand the trace. Every closed choice of matrix indices uses $d$ factors, and each choice contributes a positive product of entries of $C$ and a positive fixed multiplier. Every exponent $d,d-2,\ldots,-d$ occurs:
\begin{equation}
 \mathcal M_{a,d}(x)=\sum_{h=0}^d c_hQ_1^{(d-2h)x},\qquad c_h>0.
 \label{merlaurent}
\end{equation}
It is a Laurent polynomial in $Q_1^x$, equivalently a finite sum of shifted coshes plus the constant term if $d$ is even: each opposed pair combines as
\begin{equation}
 c_hQ_1^{(d-2h)x}+c_{d-h}Q_1^{-(d-2h)x}
 =2\sqrt{c_hc_{d-h}}\cosh\!\left((d-2h)x\log Q_1+\tfrac12\log\frac{c_h}{c_{d-h}}\right).
\end{equation}
This derives the real formula across the helm, rather than interpolating between separately fitted arms.
\begin{theorem}[Meridian recurrence]
For the nonconstant line in \eqref{mertrace}, let
\begin{equation}
 \chi_{d,3}(z)=\prod_{h=0}^d(z-Q_1^{d-2h})=\sum_{i=0}^{d+1}p_i z^i.
\end{equation}
Its successive readings $M_k=\mathcal M_{a,d}(k)$ obey the minimal homogeneous recurrence
\begin{equation}
 M_{k+d+1}=-\sum_{i=0}^d p_iM_{k+i},\qquad
 \lim_{n\to\infty}\log(M_{n+1}/M_n)
 =\lim_{n\to\infty}\log(M_{-n-1}/M_{-n})=d\log Q_1.
 \label{mingrowth}
\end{equation}
The coefficients are integers, the constant coefficient is $(-1)^{d+1}$, and $\chi_{d,3}(z)=(-1)^{d+1}z^{d+1}\chi_{d,3}(z^{-1})$.
\end{theorem}
\begin{proof}
The displayed modes are distinct and all have nonzero coefficients. A recurrence must annihilate each mode (Vandermonde independence), making the product the minimal polynomial for the sequence. The roots are algebraic integers stable under inversion and conjugation, so the coefficients are rational algebraic integers. The highest and lowest powers dominate on the corresponding outward arms. The recurrence is reversible on every residue window because the constant coefficient is a unit. Thus the full edge sequence has a period modulo every modulus, not merely an eventual period.
\end{proof}
\section{The Kepler tree and its advantages over the Vieta tree}
A reduced Farey address $p/q$ in $[0,1]$ labels the corresponding Markov number $\M pq$. Start with the endpoint labels $1,2$ at $0/1,1/1$ and opposite label $1$. Inserting a mediant replaces the opposite entry $o$ by $3mn-o$ for neighbor labels $m,n$. Continuing this operation gives the usual Vieta tree, whose edges are one outward mutation. In a Kepler arrangement the same fraction keeps its label, but its children are
\begin{equation}
 \frac pq\longmapsto\frac{p}{p+q},\quad\frac{q}{p+q}\qquad(0<p<q).
 \label{kepler}
\end{equation}
The parent of $r/s$ is $\min(r,s-r)/\max(r,s-r)$, so the denominator decreases on each inverse step. Every reduced proper fraction occurs precisely once. The original Kepler fraction rule is from \cite{Kepler,Mathar}; the relationship with Calkin--Wilf and Stern--Brocot trees and Christoffel/Cohn words has earlier antecedents \cite{Gyoda,Reutenauer}. Our use of the Markov reading and the colored Meridian structure is distinct from the underlying fraction rule. We make no claim of historical priority for fraction trees or tricoloring alone.

The first different edge is already visible at $\M13=13$. Its Vieta children have labels $34,194$; its Kepler children read $34,169$. Both arrangements contain all triples by address, but the Kepler edges reveal the corridors of Chapter 1. They need not correspond to single Vieta mutations. Figure~\ref{fig:twotrees} makes their distinction explicit.

\subsection{Edge tricoloring, three corridors and their degrees}
Give each edge the color of the family it crosses (the phasor). A red edge lies on AA and AB, orange lies on A1 and AB, and blue lies on A1 and AA. At the site $5$ the blue edge returns to $2$, the red edge goes to $13$, and orange goes to $29$. Given the successive ordered colors $(i,l,h)$ at a fork (incoming, smaller, larger child), the two child states are $(l,i,h)$ and $(h,i,l)$. This defines the rooted registration from $(B,R,O)$ at $5$.

In the signed coordinate system of Chapter 1 the three edge operations on columns are
\begin{equation}
 R:(p,q)\mapsto(p,-2p-q),\quad
 O:(p,q)\mapsto(p+2q,-q),\quad
 B:(p,q)\mapsto(p,-q).
\end{equation}
They are involutions; reduction to the ordinary representative gives the two children and one parent in \eqref{kepler}. A Meridian alternates two colors, with the third color identifying the phasor. On each alternating path apply the associated label-preserving reflection $J$ on odd steps:
\begin{equation}
\begin{array}{c|c|c|c}
\text{family}&\text{order}&J(p,q)&(a,d)\\\hline
\text{A1}&OB&(p+q,-q)&(p,q)\\
\text{AA}&RB&(p,-p-q)&(q,p)\\
\text{AB}&RO&(q,p)&(-q,p+q)
\end{array}
\end{equation}
The product of $J$ and the first edge matrix, in the final coordinates, sends $(a,d)$ to $(a+d,d)$. Since the reflections preserve labels, this proves the line description of Chapter 1 at every edge index, including through the helm. The degree is $|q|$, $|p|$, or $|p+q|$ in these signed columns.

The \emph{helm} is the site where the two outward Meridian arms meet. To compute its degree from an ordinary fraction $p/q$, use the six column choices
\begin{equation}
 (p,q),\ (p,-p-q),\ (p+q,-p),\ (q,p),\ (q,-p-q),\ (p+q,-q).
\end{equation}
In each case the inward color selects the family of the two outward edges in the table. Substitution gives
\begin{equation}
 d=p+q,
 \qquad d_{\rm small}=2p+q,\quad d_{\rm large}=p+2q.
 \label{degree}
\end{equation}
The boundary helms have degrees one and two. The matrices are identity modulo two; starting at $(1,2)$ the family whose step parameter is even is A1. Thus A1 degrees are even and AA and AB degrees are odd. The limit \eqref{mingrowth} consequently controls the arithmetic log growth from the Farey degree of the helm, not merely by the level of physical descent.
\begin{center}\includegraphics[width=\linewidth,height=.60\textheight,keepaspectratio]{figures/v56_Figure_4AB_Farey_Trees.pdf}\captionof{figure}{The Vieta tree (A) and Kepler tree (B), retaining the actual Markov value of each fraction. Follow the first change in adjacency at $13$. The former uses single Vieta mutations, the latter connects consecutive Meridian sites. Original paired-tree figure.}\label{fig:twotrees}\end{center}\clearpage
\subsection{Modular periodicity at an explicit modulus}
Take Fibonacci numbers $F_0=0,F_1=1,F_{n+1}=F_n+F_{n-1}$. For $s\ge2$, the Fibonacci matrix gives
\begin{equation}
 \begin{pmatrix}1&1\\1&0\end{pmatrix}^{2s}\equiv F_{2s-1}I \pmod{F_{2s}},
 \qquad F_{2s-1}^2\equiv1\pmod{F_{2s}}.
\end{equation}
On the degree-one row, an $s$-edge shift multiplies the label by $F_{2s-1}$ modulo $F_{2s}$. In the signed Farey frame, the shear $(p,q)\mapsto(p+sq,q)$ maps the seed readings to $1,F_{2s+1},F_{2s-1}$. Their modular multipliers are $F_{2s-1}^q$. The Farey recursion preserves this multiplier at every mediant, since $q_1+q_2$ and $q_1-q_2$ have the same parity. Along every Meridian,
\begin{equation}
 v(a+(k\pm s)d,d)\equiv F_{2s-1}^{d}v(a+kd,d)\pmod{F_{2s}}.
 \label{fperiod}
\end{equation}
A1 therefore has a period dividing $s$; AA and AB, a period dividing $2s$. At $s=3$ the modulus is $8$ and the multiplier is $5$ on the odd-degree families. Figure~\ref{fig:mod8} displays this effect across the full radial arrangement. The table also gives a direct computation on the Meridian through $5$, with signed coordinate $(a,d)=(-2,3)$:
\begin{equation}
 (M_{-3},M_{-2},M_{-1},M_0,M_1,M_2,M_3)=(7561,433,29,5,13,169,2897).
\end{equation}
From the roots $Q_1^3,Q_1,Q_1^{-1},Q_1^{-3}$ the recurrence is
\begin{equation}
 M_{k+4}=21M_{k+3}-56M_{k+2}+21M_{k+1}-M_k.
\end{equation}
Taking every second step produces the repeating residues $5,1,1$ modulo $8$. The same recurrence holds through the helm as on either arm, a feature of the Meridian organization that is not automatic for a Vieta branch passing through a turning point.

\subsection{Modular circles and bridges on the extended tree}
Fix a modulus $m$ and a reduced word in the physical colors. A site retains a continuation profile, namely the map $\phi_S(z)=(\mathcal V_S z)_1$ on the finite orbit of the seed frame $(1,1,1)$ modulo $m$. Here $\mathcal V_R$ changes the first coordinate to $3YZ-X$, $\mathcal V_B$ changes the third to $3XY-Z$, and $\mathcal V_O$ changes the second to $3XZ-Y$. The profile uses the actual word $S$ and the ordered starting frame. A reflected path is not necessarily a reflection of its attached branches. To test the latter, give a directed profile $(\phi,w)$ the initial class $\tau_0=\phi(1,1,1)$, with $w$ the incoming color; iteratively refine by
\begin{equation}
 \tau_{n+1}(\phi,w)=\left(\tau_n(\phi,w),
 \{\!\{\tau_n(\phi\circ\mathcal V_d,d):d\ne w\}\!\}\right).
 \label{refinement}
\end{equation}
A multiset retains duplicate classes. Refinement stabilizes on the finite orbit; equality of stable types gives a branch-by-branch isomorphism of numerical half-trees, and the converse follows from invariance of every refinement. A bridge is a palindromic path whose paired endpoints and offshoots have matching directed types. A registered circle is a return of the entire continuation profile with the next letter and color registration restored. They are modular symmetries, not physical circuits in a tree.

Earlier research computed verified examples of these symmetries. Their significance here is that an aligned return at two sites can be checked for both the path and the offshoots. However, one equality of central labels does not establish equality of the entire profiles. The future use of incompatible symmetry types to rule out a collision requires an additional implication from the collision itself. This article uses the exact word-dependent returns in Chapter 5, not this unestablished implication.
\figpage{.85}{figures/v67_Figure_09_Kepler_Mod8_Detail.pdf}{Circularized Kepler tree modulo $8$, using the original detailed radial plate with $1,025$ sites. Three residue colors encode labels $1,2,5$; the highlighted marks follow the explicit three-edge and six-edge periods. The lower strip follows the A1 Meridian through 13; the table compares whole-word periods.}{fig:mod8}
\clearpage
\section{Unbounded Kepler families I: comparing long runs}
\subsection{From the colored tree to actual insertion frames}
The present work builds on Doan’s approach to eventual uniqueness \cite{Doan}, the double-mesh verification of Fang, Li, Liao, Lu and Tang \cite{Fang}, and the author’s earlier lattice certificates. Gaster and Loustau’s identity for the sum of distinct Lagrange numbers \cite{Gaster} motivates treating an entire subtree as a region of known weight, but a count with multiplicity cannot establish injectivity. The previous two chapters describe the geometry visible on the Kepler arrangement; the next three make use of the original Farey insertion words associated with its sites. These are different words from the physical edge colors. At any interior fraction its two insertion parents are recovered from the coprime numerator and denominator by the determinant-one equations. This allows an arithmetic test to follow the actual Vieta word from the Kepler location rather than a fitted ray in the drawing.

Write $F(p,q)=\log Q_{\M pq}$ for a positive reduced fraction in $[0,1]$. The established geometric length of the modular punctured torus has a homogeneous convex extension: on integral primitive slopes twice $F$ is the simple geodesic length. In particular, convexity gives subadditivity and upper bounds by endpoint chords \cite{Fock,McShaneRivin}. The root chord and the tangent at the Fibonacci end yield the bounds used below:
\begin{equation}
 0.962q<F(p,q)<0.963q+0.801p<1.77q.
 \label{lengthbound}
\end{equation}
The lower bound comes from the minimum of $F$ at fixed denominator, at the Fibonacci endpoint (use the fixed-denominator ordering \cite{Lagisquet} and the homogeneous extension), with $\log Q_1>0.962$. The upper bound uses $\log Q_1<0.963$ and $\log Q_2-\log Q_1<0.801$. No numerical unicity is needed for the map $F$.

For the finite base, use the independently computed double-mesh certificate in \cite{Heffern268}, which establishes that all maxima with $F(p,q)\le 2^{447}$ are distinct. A subsequent working certificate extends the base to $T_0=(11/8)2^{447}$; we retain its reported initial rank, $>4.51253704\cdot10^{268}$, as a computational input in the historical construction. No part of the analytical argument assumes the general Markov conjecture. The passage from a finite base to an unbounded comparison is the main point of the following theorems.

At a directed insertion side $(U,V_0)$ the columns are Farey neighbors; let $m$ be the label at $U$, $y$ at $V_0$, and $o$ at the opposite column. Choose $V_0$ to be the insertion parent on the designated side, with the two root endpoints treated using each other. Put $L=\log Q_m$ and $D_m=9m^2-4$. The label at $jU+V_0$ satisfies the actual catenary recurrence. Solving with initial labels $y,o$ gives
\begin{align}
 y_j&=\alpha Q_m^j+\beta Q_m^{-j},\\
 \alpha&=\frac{Q_my-o}{\sqrt{D_m}},\qquad \beta=\frac{o-y/Q_m}{\sqrt{D_m}},\qquad
 \alpha\beta=\frac{m^2}{D_m}.\label{asym}
\end{align}
The product follows from the Markov equation. For the canonical parent choice, $0<\beta\le\alpha$. The leading multiplier for the height is $C=3\alpha$, since $Q_{y_j}/(3y_j)\to1$.

Let $P=AU+BV_0$ with positive coprime weights and let $k=\lfloor A/B\rfloor$. Convexity and homogeneity give the support estimate
\begin{equation}
 0\le F(P)-A L-B\log C\le B\exp(-2kL).
 \label{chord}
\end{equation}
Indeed the convex function $x\mapsto F(xU+V_0)-xL$ decreases to $\log C$; at integer $k$ evaluate \eqref{asym}, using $Q_{y_k}\le3y_k$ and $\log(1+t)\le t$. If $V=V_0+tU$ is a later neighbor on the same side, use the canonical coefficients $A+tB,B$. In particular, putting $W=V+kU$ and $X=F(W)$ gives
\begin{equation}
 \left\lfloor\frac{A+tB}{B}\right\rfloor L\ge X-2L,
 \qquad
 \left\lfloor\frac{A+tB}{B}\right\rfloor L\ge T/B-3L,
 \label{twocriterion}
\end{equation}
where $T=F(P)$. The inequalities follow from subadditivity, the bound $F(V_0)\le 2L$, and rounding the quotient down. The reference depends on the actual site. The two competing runs may have completely different references.

\subsection{Why the leading algebraic terms cannot agree}
For two different terminals at the same height form the quotient of the leading expressions,
\begin{equation}
 \Lambda=Q_{m_1}^{A_1}C_1^{B_1}Q_{m_2}^{-A_2}C_2^{-B_2}-1,
 \label{Lambda}
\end{equation}
where the first coefficients have been converted to their canonical side as in \eqref{chord}. The two quadratic fields have a real compositum of degree at most four. If $\Lambda=0$, taking the field norm gives
\begin{equation}
 \left(\frac{9m_1^2}{9m_1^2-4}\right)^{B_1}
 =\left(\frac{9m_2^2}{9m_2^2-4}\right)^{B_2}.
 \label{normcomp}
\end{equation}
All Markov entries are units modulo three by mutation; the powers of three in this equality force $B_1=B_2$. Strict decrease of the rational bases then forces $m_1=m_2$. It remains to show equality of the reference \emph{label} cannot be mistaken for equality of the actual reference site.

Use Cohn matrices at actual sites, starting with
\begin{equation}
 A_1=\begin{pmatrix}2&1\\1&1\end{pmatrix},
 \qquad A_2=\begin{pmatrix}5&2\\2&1\end{pmatrix}.
\end{equation}
Ordered product inserts a mediant. They have determinant one, upper-right entry $m$ and trace $3m$. Write $r_m$ for the lower-right entry at that site, not a single function assigned to the integer $m$. For ordered neighboring sites of labels $m,n$ and inserted label $t$, multiplication and the trace identity give
\begin{align}
 t&=3mn-(nr_m-mr_n),\\
 mr_t-tr_m&=-n,\qquad nr_t-tr_n=m.\label{cohnorder}
\end{align}
The initial opposite label is one. The last two relations show that the new opposite labels on the child edges are the displaced endpoints, so induction proves the identities. They also show that $r_m/m$ strictly decreases along increasing slope, with interior readings in $(1/2,1)$. Any two sites occur together at some finite Farey refinement. Thus the lower-right ratios distinguish sites independently of unicity. At each interior site of label $m$, its two choices of ordered parent ratio $y/o$ modulo $m$ are $r_m,-r_m$ and square to $-1$ modulo $m$. The parents are coprime by Vieta descent. These statements can be checked directly by \eqref{cohnorder}.

If $m_1=m_2=m$ and the leading terms agree, $C_1/C_2$ is a unit: its positive integral power is a power of the unit $Q_m$, so both it and its inverse are integral over the algebraic integers. Its rational trace equals
\begin{equation}
 \frac{3m(y_1o_2+o_1y_2)-2(y_1y_2+o_1o_2)}{m^2}.
 \label{traceleading}
\end{equation}
Integrality forces $m\mid 2(y_1y_2+o_1o_2)$. In the even case the parents are both odd and $m\equiv2\pmod4$, so $m\mid y_1y_2+o_1o_2$ as well. This gives product $-1$ for the two modular ratios. Since each ratio squares to $-1$, the ratios agree. The half-interval for $r_m/m$ fixes the sign and the strict ordering fixes the actual site. Its ordered side also agrees. (The two boundary labels have one canonical side each.) Equality of the remaining powers of $Q_m$ then gives equality of the terminal address. Hence for different terminal sites, $\Lambda\ne0$.

\subsection{A quantitative logarithmic comparison}
The real case of Matveev's estimate \cite[Theorem 9.4]{BMS} for four algebraic terms over a real field of degree at most four bounds the nonzero $\Lambda$ from below. For a pivot label $m$ the absolute logarithmic height of $Q_m$ is $L/2$. The minimal polynomial of $C$ divides
\begin{equation}
 D_m C^2-3D_m yC+9m^2=0.
\end{equation}
Using the positive conjugates and $y\le m$ for interior pivots, modified heights $2L,12L$ can be used for the two terms. At the endpoint $m=1$ with $y=2$, the same bound follows from $h(C)\le\log(6\sqrt5)<3L$. Since the exponents are less than $2T$ by \eqref{lengthbound}, we may take
\begin{equation}
 K=2^{59}(1+\log(2T))L_1^2L_2^2,
 \qquad \log|\Lambda|>-K.
 \label{matveev}
\end{equation}
Here the explicit overestimate is $1.4\cdot30^7\cdot4^{4.5}\cdot16(1+\log4)\cdot576<2^{59}$. At alleged equal height $T>2^{447}$, the two supports \eqref{chord} instead give
\begin{equation}
 |\Lambda|\le8T\exp(-2K)<\exp(-K)
 \quad\text{if both }\left\lfloor A_i/B_i\right\rfloor L_i\ge K.
\end{equation}
This contradicts \eqref{matveev}. Thus an equal-height pair must have at least one short run relative to its own actual reference.
\begin{theorem}[Mutual distinctness for small insertion parents]\label{thm:smallparents}
The labels on the family of all terminal sites whose smaller Farey parent label has reduced denominator at most $2^{128}$ are mutually distinct, with no upper bound on their heights.
\end{theorem}
\begin{proof}
Each terminal belongs to a canonical ray $AU+V_0$ with $B=1$ and reference denominator at most $2^{128}$. Combine the two leading constants into $C_1/C_2$ and apply Matveev to three terms; the product of modified heights is at most $48L_1L_2(L_1+L_2)$. It follows that in \eqref{matveev} we may instead take
\begin{equation}
 K_3=2^{48}(1+\log(2T))L_1L_2(L_1+L_2).
\end{equation}
Indeed $1.4\cdot30^6\cdot3^{4.5}\cdot16(1+\log4)\cdot48<2^{48}$. For $T\ge2^{447}$ the two $L_i<2^{129}$, and at the lower limit $K_3<2^{445}$, while $T-2^{130}>2^{445}$. The ratio $(T-2^{130})/(1+\log(2T))$ increases thereafter. The actual ray has $A L\ge T-2L$, so the contradiction above excludes every pair with both smaller-parent denominators in the stated range. The initial finite theorem covers $T\le2^{447}$. The roots themselves are unique by descent.
\end{proof}
This is an unbounded theorem on a set of addresses. It does not prove their individual uniqueness against sites with unrestricted parent denominators. The distinction is fundamental: proving injectivity on an infinite subset neither establishes the conjecture globally nor gives the initial rank of the full sequence.

\subsection{Two variable runs}
Use the depth-ten Kepler layout to select $1,024$ canonical directed parent sides at its $513$ sites, including the boundary directions. Add $64$ selected right-facing sides from a fixed refined Farey mesh to obtain $1,088$ directed sides. The source file records the coordinates. Every terminal of the form
\begin{equation}
 W=V+kU,\qquad P=aU+bW,\qquad k,b\ge1,\quad 1\le a\le2^{70},\quad \gcd(a,b)=1
 \label{two}
\end{equation}
belongs to the specified family, including the reference rays themselves. The second step uses an actual insertion parent of $W$. The two run lengths $k,b$ are unrestricted.

For a least repeated label within the union the two reference labels are strictly smaller and their sites are distinct if their labels differ; the general Cohn argument above also covers any equal pivot labels. Let $X=F(W)$ and $L=F(U)$. The first frame gives a run product at least $X-2L$, and the second gives
\begin{equation}
 \lfloor b/a\rfloor X\ge T/2^{70}-2X.
\end{equation}
Take $S=2^{59}(1+\log(2T))$, and set
\begin{equation}
 Y=\begin{cases}2^{15},&T\le2^{1024},\\2^{105}(1+\log(2T)),&T>2^{1024},\end{cases}
 \qquad Z=2^{83}(1+\log(2T))Y^2.
\end{equation}
For $T>2^{447}$, these satisfy $T/2^{70}>4SY^2Z^2$ and $SY^2Z^2>2Z$. In the lower window when both $X_i>Y$, the finite narrow-side certificate is used (described with the finite tests below). In the upper window their first frames already exclude the equality, by $L_i\le2^{11}$ and the estimate above. Otherwise $X_1\le Y$ after exchanging sides. If $X_2\le Z$, use both second frames; if $X_2>Z$, use the second frame at the first site and the first frame at the second. In both cases their run products exceed the corresponding Matveev bound. If a terminal is itself $W$, the first frame is sufficient. This proves mutual distinctness on \eqref{two} using the indicated finite inputs, without a ceiling on $T$. For the finite lower-window step, take the first narrow cut on each original side of the depth-ten layout at scale $2^{4160}$; on the extra sides advance to the first $k$ with $D_mD_{y_k}>128\cdot2^{4160}$. The exact computations bound every cut height by $2^{15}$ and certify all $524,800$ original interval comparisons, $65,536$ cross comparisons with the extra sides, and $2,080$ additional internal comparisons. The original receipts are retained, and the last two collections were newly tested at squared-length cap $8\cdot 2^{2048}$. These are internal comparisons through $2^{1024}$, not comparisons against unrestricted exterior sites. The next chapter gives the integer lattice acceptance rules. The corresponding finite input archives are identified in the reproducibility supplement, with their audit scope retained.
\begin{figure}[h]
\centering
\includegraphics[width=.88\linewidth]{figures/two_reference_induction.pdf}
\caption{The simultaneous long-run comparison. Starting at the actual frames, form the quotient and next reference on each side. Here $L_i=F(U_i)$, $K$ is given by \eqref{matveev} and each run product is computed in its canonical frame. A short step may arise on only one side. The finite induction in Chapter 4 bounds the remaining steps without assuming that the two depths are equal.}
\end{figure}

\subsection{The discarded entry and physical companion bounds}\label{sec:companions}
Let $(a,b,M)$ be a sorted nontrivial maximal triple, $a\le b<M$ and $o=3ab-M$ its discarded entry (so $(a,b,o)$ is the preceding triple). The quadratic in $b$ has smaller root at most $\max(a,o)$ by evaluating the Markov polynomial at that value. Thus $b\ge(3\min(a,o)-1)\max(a,o)$ and $M\ge(3a-1)b$. In the case $o=1,a\ge2$, solving the quadratic gives $b=(3a+\sqrt{5a^2-4})/2$ exactly. If $a,o\ge2$, then $b\ge5a$, which is stronger. For $M\ge13$ the case $a=1$ is immediate. Consequently
\begin{equation}
 M\ge \frac{3a}{2}(3a+\sqrt{5a^2-4})-1\ge\frac{15a^2}{2}-1,\qquad o<M/2.
 \label{eq:avg-envelope}
\end{equation}
The bound on $o$ uses $o<b$ and $M\ge2b$. It is sharp on parts of the predecessor-one catenary family. If a fixed numerical $c$ were a physical parent and a discarded predecessor at the same maximum $M\ge13$ (even across different purported wings), the positive discriminant readings $h=3Mc-2e$ and $S=3(b^2-a^2)$ would satisfy
\begin{equation}
 h^2=M^2(9c^2-4)-4c^2,\qquad S^2=M^2(9c^2-4)-8Mc-4c^2.
\end{equation}
Both lie strictly between $2Mc$ and $3Mc$ (use $c\le M/2$; for the lower bound on $S$ at $c=1$ use $M^2-8M-4>0$). Subtraction gives $(h-S)(h+S)=8Mc$, hence $4/3<h-S<2$, an integer contradiction. A shared predecessor determines both parent squares, and a shared parent determines the remaining parent by Vieta. Thus all six physical labels $a,b,o,a',b',o'$ of a hypothetical repeat at $M\ge13$ differ. The small seeds are individually checked. These elementary constraints will be used both in the long-run arguments and in the inverse reading on Kepler returns.

\subsection{Collision exclusion using catenaries with bounded host Markov numbers}\label{sec:avg-host}
The discarded entry $o$ is the fixed Markov number of the catenary containing the two parents. It is not the last common Farey ancestor. For an actual predecessor $o=3ab-M$, put $d_o=9o^2-4$ and
\begin{equation}
 L_o=\frac{d_o M-4o+3\sqrt{d_o}(b^2-a^2)}{2d_o},\quad
 \overline L_o=\frac{d_o M-4o-3\sqrt{d_o}(b^2-a^2)}{2d_o}.
\end{equation}
Directly from $a^2+b^2=Mo$, $3ab=M+o$ these satisfy
\begin{equation}
 L_o+\overline L_o=M-k_o,\quad L_o\overline L_o=p_o,\quad
 k_o=4o/d_o,\quad p_o=9o^4/d_o^2.
\end{equation}
Both readings are positive and $d_o L_o$ is an algebraic integer: when $o$ is odd the half-integral coefficients have the same parity by the Markov equation modulo 2, and when $o$ is even the square-root factor is twice an algebraic integer. For two actual predecessors $o<o'$ at a common maximum, both $k,p$ decrease strictly. The larger root therefore increases, and the smaller decreases. Let $\delta=k_o-k_{o'}>0$, $\epsilon=p_o-p_{o'}>0$, $\beta=\overline L_o-\overline L_{o'}>0$. Subtract the product equations to obtain
\begin{equation}
 \beta=\frac{\epsilon/L_o+p_{o'}\delta/(L_oL_{o'})}{1-p_{o'}/(L_oL_{o'})},\qquad
 L_{o'}-L_o=\delta+\beta.
\end{equation}
Using $p_o\le9/25$, $p_o-1/9\le8/(25o^2)$, $L_o>M-1$, $M\ge2o$ bounds $\beta<1/(o^2M)$ and $\delta+\beta<1/o$. If the quadratic fields agree, set $D=\operatorname{lcm}(d_o,d_{o'})$. The nonzero algebraic integer $D(L_{o'}-L_o)$ has positive absolute norm
\begin{equation}
 1\le D^2(\delta+\beta)\beta<\frac{D^2}{o^3M},
 \qquad M<\frac{D^2}{o^3}.
 \label{eq:avg-samefield}
\end{equation}
This is an elementary finite height ceiling for these pairs. In the biquadratic case the mixed conjugates do not shrink: the resultant of the two quadratic polynomials is $\epsilon^2+\delta\epsilon(M-k_o)+\delta^2p_o$, affine in $M$. Thus the same norm argument does not dispose of different fields.

\subsubsection{Explicit logarithmic-form cutoff}
We give the unconditional immediate-predecessor specialization of Doan's more general positive trace estimate \cite{Doan}. On the actual $o$-hosted catenary, $L_o$ is multiplied by $Q_o^2$ under $(a,b)\mapsto(b,3ob-a)$. Descending the pair with $o$ held fixed gives ordered entries $r,s\le o$ and a seed $\alpha_o$ with
\begin{equation}
 L_o=\alpha_o Q_o^{2n},\qquad
 \frac1{9o}\le\alpha_o\le o,\qquad
 h(\alpha_o)\le\frac52\log(3o).
\end{equation}
Indeed the two conjugates have product $p_o<1$ and sum at most $o$, and multiplication by $d_o$ clears their algebraic denominators. Their product of archimedean maxima with 1 is at most $o$. The primitive polynomial has leading coefficient at most $d_o^2$, giving the height bound. The seed $o=1$ has $\alpha_1=3/5$. Here $h(\alpha)$ denotes logarithmic absolute algebraic height, not the height of a Markov label.

For two actual predecessors, writing $X=\log M$, $\ell=\log(3o)$, $\ell'=\log(3o')$,
\begin{equation}
 0<\left|\frac{\alpha_o}{\alpha_{o'}}Q_o^{2n}Q_{o'}^{-2n'}-1\right|<\frac{5}{4M}.
\end{equation}
The exponents have absolute bound $5X$, the field degree is at most four, and the three logarithmic-form height parameters can be taken to be $2\ell,2\ell',10(\ell+\ell')$. The explicit real product-minus-one theorem of Matveev \cite{Matveev}, in the form also used in \cite{Doan}, then gives
\begin{equation}
 X<\log(5/4)+A[1+\log(5X)],\qquad A=2.25\times10^{14}\ell\ell'(\ell+\ell').
 \label{eq:avg-matveev}
\end{equation}
For clarity the constant follows by bounding $1.4\,30^6 3^{4.5}16(1+\log4)\cdot40<2.25\times10^{14}$. If $u=\log(5A)$, monotonicity of $X-A[1+\log(5X)]$ above $A$ gives $X<A[u+2\log u+2]$: at that right endpoint the difference is greater than $A(1-\log2)>\log(5/4)$.

Use the published height $\log Q_M\le2^{447}$ \cite{Heffern268}. If $\ell\ell'(\ell+\ell')\le4.5\times10^{117}$ then $A\le1.0125\times10^{132}$ and $X<323A<3.271\times10^{134}$, already in that verified interval. Therefore every putative repeat satisfies
\begin{equation}
 \ell\ell'(\ell+\ell')>4.5\times10^{117}.
 \label{eq:avg-smallpred}
\end{equation}
This uses the published lower-bound certificate and an unconditional logarithmic-form theorem, not the later conditional ingredients of upper-bound research. It excludes at all heights pairs with both predecessor logarithms at most $1.3\times10^{39}$, a statement strictly different from extending the initial rank.

\subsubsection{Including the smaller actual parent}
For a choice $c=a$ instead of $c=o$, the single-coordinate exponential part of the $c$-hosted catenary at consecutive readings $(r,s)$ is
\begin{equation}
 U_c(r,s)=\frac{d_c s+\sqrt{d_c}(3cs-2r)}{2d_c},
 \quad U_c+\overline U_c=s,\quad U_c\overline U_c=c^2/d_c.
\end{equation}
It multiplies by $Q_c$ under forward advance. The same actual descent gives $U_c(b,M)=\gamma_c Q_c^n$, with seed polynomial $d_c\gamma_c^2-d_c s_0\gamma_c+c^2=0$, $s_0\le c$. Its height is at most $(3/2)\log(3c)$, and $1/(9c)\le\gamma_c\le c$.

Choose independently either smaller parent or discarded predecessor in each site. Call the single-coordinate choice $q=1$ and the red product choice $q=2$. Both larger exponential readings exceed $M-1$. If both have $q=1$, their root sums are $M$ and the unequal product terms imply distinct readings with difference $<1/M$. If both have $q=2$, the preceding calculation applies. In the mixed case the red reading has a subtracted $4c/(9c^2-4)>4/(9c)$, exceeding the single-coordinate tail $2/(5M)$ since $M\ge2c$. Thus the mixed difference is nonzero and $<1$. The same logarithmic-form comparison, now with coefficient-height parameter $(4q+2)\ell+(4q'+2)\ell'$, yields \eqref{eq:avg-matveev} with $A=2.25\times10^{13}\ell\ell'[(4q+2)\ell+(4q'+2)\ell']$. This proves \eqref{eq:avg-smallpred} with
\begin{equation}
 \ell=\log(3\min(a,o)),\qquad \ell'=\log(3\min(a',o')).
\end{equation}
For two $q=1$ choices the squared error $O(M^{-2})$ improves the product threshold to $1.5\times10^{118}$. In particular one site of every hypothetical repeat must have both actual labels $a,o>K$, for any integer $K$ with $\log(3K)\le1.3\times10^{39}$. Since $b\le M/(3a-1)$ and $a^2/M<1/6$ by \eqref{eq:avg-envelope}, $o=(a^2+b^2)/M<1/6+M/(3a-1)^2$. The retained site must lie in the explicit band
\begin{equation}
 K<a<\frac{1+\sqrt{M/(K-1/6)}}3.
\end{equation}
This can be tested directly on candidate least-parent squares from the arithmetic reconstruction in the companion paper \cite{HeffernParity}. It is a uniform restriction on the remaining collision domain, not a statement that the band is empty.

\addedfig{v3_host_region.pdf}{The predecessor logarithmic product exclusion. The shaded region is certified at arbitrary maximum height by the logarithmic-form inequality and the published verification. Axes are logarithms of the actual chosen host logarithms, not logarithms of the unknown maximum. The symmetric threshold and asymmetric extensions are visible.}{fig:v3-host}

\subsubsection{General positive trace paths and a common-field norm}
For a genuine marked start $x\ge y$ with discarded $c$, write $d=9c^2-4$, $Q=Q_c$, $t=(Qx-y)/c$, $w=3c/\sqrt d$. Following the actual trace construction of \cite{Doan}, start with
\begin{equation}
 B=\begin{pmatrix}wt&t\\(w^2-1)/t&w/t\end{pmatrix},\qquad E=\operatorname{diag}(Q^{-1},Q).
\end{equation}
The matrices $B,EB$ have determinant one and traces $3x,3y$. Each increasing path is a positive product word in these matrices with $q$ letters including $p$ copies of $EB$; its trace divided by three gives $M$. The positive Laurent expansion in $t$ has top term $G=w^qt^qQ^{-p}/3$ and lower exponents $q-2,q-4,\ldots$. Since $N(t)=-1$, $N(G)=(9c^2/d)^q/9$ (positive norm here after the conjugation of the square-root factor); moreover $d^{\lceil q/2\rceil}G$ is integral from the explicit expression $G=3^{q-1}(Qx-y)^qQ^{-p}/\sqrt d^{\,q}$. Row sums at $t=1$ bound the coefficient sum by $(2/3)(w+1)^qQ^p$. As $t^2\ge Q$, this gives
\begin{equation}
 0<\frac{M-G}{G}<C(c,q,p)M^{-2/q},\qquad C(c,q,p)=18\,2^q(3c)^{2p+2}.
\end{equation}
For two distinct labels at the same maximum, compare leading terms in a common field. The leading terms cannot coincide on distinct genuine paths (Doan's Lemma 3); on a common start their norm at 3 forces equal $q$, and then equality forces $p$ and hence the same primitive word. With $q_*=\max(q_1,q_2)$, $D=\operatorname{lcm}(d_1^{\lceil q_1/2\rceil},d_2^{\lceil q_2/2\rceil})$, $C_* =\max(C_1,C_2)$, the two small relative tails case yields
\begin{equation}
 1\le |N(D(G_1-G_2))|<2D^2 C_*(9/5)^{q_*} M^{-2/q_*}.
\end{equation}
If either relative tail is not small, $\log M\le(q_*/2)\log C_*$ directly. Thus in either case
\begin{equation}
 \log M<\frac{q_*}{2}\log\big(2D^2 C_*(9/5)^{q_*}\big).
\end{equation} With $c_1=c_2=c$, this implies the convenient ceiling $(3q_*^2+4q_*)\log(3c)$. The algebraic difference has divisor $3^{\min(q_i)-1}$. Taking norms squares this rational divisor. On a common start with equal $q$, if $4\mid p-p'$ gain a further $3^{2(1+v_3(p-p'))}$, by $Q^2+1=3cQ$ and the binomial lifting of the fourth power. This strengthens the norm ceiling in the small-tail branch; preserve the original bound in the other branch. For a common starting pair a physical Vieta depth $d_0$ bounds word length by $F_{d_0+3}$ through repeated addition, making the bound useful even when the two paths' other field references would differ.

\subsection{Word-dependent ternary arithmetic}\label{sec:avg-words}
We now use a different arithmetic feature of the actual insertion word: its Farey parity determines which starting label is read modulo three. The signed floor and circular moment statistics determine the next ternary digit. The trace matrices in the preceding subsection are kept as the starting frame; the word letters are not the tricolored physical edges.

\subsubsection{The cyclic diagonal-stay filtration}
For the preceding actual trace matrices introduce a formal variable $W$ into the trace matrix, setting \begin{equation} B(W)=\begin{pmatrix}Wt&t\\(W^2-1)/t&W/t\end{pmatrix}. \end{equation} For an actual lower mechanical word $\varepsilon_j=\lfloor(j+1)p/q\rfloor-\lfloor jp/q\rfloor$ ($0\le j<q$, $\gcd(p,q)=1$), the trace polynomial is
\begin{equation}
 \operatorname{tr}\prod_{j=0}^{q-1}E^{\varepsilon_j}B(W)=\sum_{h\equiv q\ (2)} W^h P_h(Q,t).
\end{equation}
A cyclic walk on the two rows with $D$ diagonal steps and $R$ corrected downward transitions has degree $h=D+2R$ and absolute $t$ exponent at most $D$. This proves the parity restriction and a sparse filtration: since $v_3(w)=1$, only degrees $h\le k$ can affect the trace divided by three modulo $3^k$. The mechanical representation follows by concatenating determinant-one adjacent Farey words: the floor-line deviation in the first block is less than the reciprocal of its denominator, and the deviation in the next block likewise cannot cross an integer. Cyclic rotations have the same trace.

For even $q$ only the two alternating row walks contribute to $P_0$. Their alternating counts of ones differ by one: multiplication by odd $p$ permutes the $q$ residues preserving parity and the $p$ successive residues corresponding to a one have one more odd residue. Thus $P_0=(-1)^{q/2}(Q+Q^{-1})$. For odd $q$, put $S_j=\sum_{r=0}^{q-1}(-1)^r\varepsilon_{j+r\bmod q}$. The one-diagonal-stay walks give
\begin{equation}
 P_1=(-1)^{(q-1)/2}\sum_j(tQ^{-S_j}+t^{-1}Q^{S_j}).
\end{equation}
Since $Q^2\equiv-1\pmod3$, prefix parity signs reduce the sum to its first phase. Precisely $S_{j+1}=-S_j+2\varepsilon_j$, and $\sum_j(-1)^{(S_j-S_0)/2}=1$ by the permuted residues modulo $2q$ (if $p$ is odd use the complementary even count). Summation by parts gives $S_0\equiv p+(p-1)(q-1)\pmod4$. Substituting the original starting readings then gives
\begin{equation}
 M\equiv
 \begin{cases}(-1)^{q/2}c,&q\text{ even},\\
 (-1)^{p/2}x,&q\text{ odd},\ p\text{ even},\\
 (-1)^{(pq-1)/2}y,&q,p\text{ odd}
 \end{cases}\pmod3.
\end{equation}
This is a word-and-start-specific rule for the three parity classes, not a density statement.

\subsubsection{Signed floor sums and the next digit}
For even $q$ define
\begin{equation}
 E(p,q)=\sum_{r=0}^{q/2-1}(-1)^{\lfloor(2r+1)p/q\rfloor}.
\end{equation}
The degree-two coefficient counts one corrected downward turn or two diagonal stays. For the latter at $i<j$, the $t$ exponent is $(-1)^i-(-1)^j$, and the $Q$ exponent is $-S_0+2\sum_{l=i+1}^j(-1)^l\varepsilon_l$ (and the reversed signs in the other orientation). Same-parity pairs cancel modulo 3. The signs $s_i=(-1)^{\lfloor(i+1)p/q\rfloor}$ for $i<q-1$ form a parity-preserving palindrome by coprimality; opposite-parity pairs reflect with opposite weights, leaving the last sign $-1$. This reduces the coefficient to the signed odd-column sum $-E(p,q)$. Using $(c^2/d)Q(t^2-t^{-2})\equiv-xy\pmod3$ from the actual seed, the result is
\begin{equation}
 M\equiv(-1)^{q/2}[c-3xyE(p,q)]\pmod9.
 \label{eq:avg-even9}
\end{equation}
For odd $q$ put $\epsilon=p\bmod2$, $k_j=(S_j-S_0)/2$, $r=(S_0-\epsilon)/2$, and $J=r+\sum_j(-1)^{k_j}k_j$. Then $Q^{2n}\equiv(-1)^n(1-3cQn)\pmod9$ and its negative-power analogue. Expand the one-stay formula with these, using the signed sum one, to get
\begin{equation}
 M\equiv(-1)^{(q-1)/2+r}
 \begin{cases}x-3cyJ,&p\text{ even},\\y+3cxJ,&p\text{ odd}\end{cases}\pmod9.
 \label{eq:avg-odd9}
\end{equation}
Thus equality of labels in the same parity/sign class forces matching signed statistics modulo 3. This does not assert that they are the averaged rank fluctuation constants. The even statistic is half the sum of the two Hardy sums $\sum_{j=1}^{q-1}(-1)^{j+1+\lfloor jp/q\rfloor}$ and $\sum_{j=1}^{q-1}(-1)^{\lfloor jp/q\rfloor}$; see \cite{Laegeler}. The finite-state accumulator descriptions in the replay evaluate the sums by compressed Euclidean word powers, without computing huge traces. Exact modular Vieta recursion confirmed 82,191 formulas through $q=300$ on three actual frames; a fixed address residue vector modulo 108 does not determine the next digit (for example $(295,299)$ and $(187,191)$ on the first frame).

\clearpage
\section{Unbounded Kepler families II: successive variable runs}
\subsection{Advancing both actual words}
The next construction removes the bound on the first two quotients as well as that on the terminal height. Starting from a directed frame $(U,V)$, write the primitive terminal as $P=AU+BV$ with $A\ge B>0$. At each advance compute
\begin{align}
 k&=\lfloor A/B\rfloor,\qquad W=V+kU,\\
 (U,V,A,B)&\longmapsto(W,U,B,A-kB).
 \label{euclid}
\end{align}
The terminal is unchanged: $BW+(A-kB)U=AU+BV$. The next frame retains the newly reached pivot. If the remainder vanishes, primitivity makes the terminal $W$. These are genuine paths on the insertion tree, not an assumption about the appearance of a path in a circular drawing.

For $r$ runs, include addresses ending earlier and those for which, after at most $r-1$ advances, the second weight is at most $2^{64}$. This allows the last quotient to be unbounded and permits arbitrary further suffixes with the indicated transverse weight. The two initial sets are $144$ directed sides (both orientations of $64$ selected cells and two actual insertion parents of each of eight Kepler sites of denominator at least $80$) for $r=3$, and both orientations of six selected cells for $r=4$. The six closed starting intervals are recorded in Table~\ref{tab:six}. The 64-cell selection is specified in the companion selection table (zero-based cell indices). The eight additional helms are $55/89,34/89,34/81,47/81,31/80,49/80,31/81,50/81$. Their two actual insertion parents are recovered from the determinant-one equations; the exact coordinates do not depend on the angular spacing. Equal descriptions are identified by their reduced address.

\begin{table}[h]\centering
\caption{The six original cells used for the four-run result. Indices are zero-based on the original $75,908$-cell refined mesh.}\label{tab:six}
\begin{tabular}{rl}
\toprule Index&Closed interval\\\midrule
23726& $[102/511,103/516]$\\
31677& $[123/436,112/397]$\\
7456& $[25/442,28/495]$\\
50382& $[225/434,239/461]$\\
70066& $[319/368,306/353]$\\
52027& $[215/396,196/361]$\\\bottomrule
\end{tabular}
\end{table}

We shall use different reference bounds according to which side of a potential equality remains short. The logarithmic comparison at each stage says that at least one of the two next pivot heights is less than $K+2L_i$. This follows from \eqref{twocriterion} and \eqref{matveev}. If $2^u,2^v$ bound the two current pivot heights with $u\le v$, then for $1+\log(2T)\le2^{k_0-61}$ it suffices to update
\begin{equation}
 w=k_0+2(u+v),\qquad (u,v)\longmapsto(v,w).
 \label{sortedupdate}
\end{equation}
Indeed $K\le2^{w-2}$. Whichever side supplied the short step, the two new bounds are at most the sorted pair $(2^v,2^w)$. No equal-depth assumption is made. When the remaining second weight of that side is at most $2^{64}$, it cannot supply the advance if $T>2^{w+64}$, because $T\le B(X+L_i)$ and $X+L_i<2^w$.

\subsection{Finite cuts and a finite induction on the remaining runs}
The purpose of the finite certificates is to handle the lower ranges where the logarithmic estimate cannot yet force the required contradiction. At height cap $H=2^E$, choose the integer scale $S=2^{4E+64}$. In an active directed frame let $c$ be the first positive index for which
\begin{equation}
 D_mD_{\operatorname{label}(V+cU)}>128S.
 \label{cut}
\end{equation}
For $k\ge c$ the point lies in the interval from $U$ to $V+cU$; for each $1\le k<c$ the next half-cell is between $V+kU$ and $V+(k+1)U$. These intervals cover the original half-cell, including their boundaries. Short steps consume a quotient; at or below a finite cap the program tests all pairs of the first intervals whose depths (numbers of prior short steps on each side) sum to at most a prescribed $h$. Any collision outside those exclusions must make at least $h+1$ short advances across the two sites, in arbitrary order. A side which has already reached the allowed small transverse weight cannot be short: the finite step has small enough pivot height that $T\le B(X+L)$ would contradict the inherited initial certificate.
\begin{table}[h]\centering\small
\caption{Binary-exponent bounds for the finite-to-unbounded induction. The upper-infinite rows use a polynomial factor in $1+\log(2T)$, not a constant cap.}\label{tab:ladder}
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.25}
\begin{tabular}{rrrrrrrr}
\toprule
Runs& Lower $e$ &Upper $E$&Forced&$u=v$&$k_0$&Remaining&Last $w$\\
\midrule
3&447&1152&3&15&74&1&372\\
3&1152&3072&2&15&74&2&1086\\
3&3072&7680&1&15&74&3&2990\\
3&7680&$\infty$&0&11&74&4&7394\\
4&3200&9000&3&14&77&3&2989\\
4&9000&25000&2&17&77&4&8849\\
4&25000&56000&1&18&77&5&24777\\
4&56000&$\infty$&0&10&77&6&55329\\\bottomrule
\end{tabular}
\end{table}
At most $2(r-1)$ advances can occur before \emph{both} second weights have become small. Subtract the already forced advances and apply \eqref{sortedupdate} the remaining number of times and once more for the final contradiction. Table~\ref{tab:ladder} records the checked bounds. In every finite row the last $w+64$ is smaller than the lower exponent $e$. For the two infinite rows let the coefficient $2^{k_0}$ grow by a factor $\max(1,(1+\log(2T))/2^{k_0-61})$. The recurrence gives this factor to powers 69 and 517 respectively at the last bound. Since $T/(1+\log(2T))^s$ increases for $T$ above the respective lower endpoints, their lower-end tests imply all later ones. This is a finite induction, not a limit of infinitely many computations. The four-run family uses a direct complete internal certificate through $2^{3200}$ before its first row.

\begin{theorem}[Three and four variable runs]\label{thm:runs}
On the specified $144$ starting sides, all eligible three-run sites have different labels within their union. On the $12$ directed sides of the six cells in Table~\ref{tab:six}, all eligible four-run sites have different labels within their union. Both conclusions hold without an upper height cutoff, given the stated finite certificates. More generally, it suffices that the two counts of advances to the first small transverse weight sum to at most four or six, respectively.
\end{theorem}

The selection and finite checks are part of the computational theorem, not assumptions of the unrestricted Markov conjecture. The proof is the simultaneous short-step argument above. A proof for one family is not a comparison against every site in the other.

\subsection{A growing transverse allowance}
For the selected pivots $m\ge2$ and $y<m$. The two positive conjugates of $C$ have sum $3y$ and product $9m^2/(9m^2-4)\le9/8$. Their maxima with one have product at most $3y$. Consequently
\begin{equation}
 h(C)\le\log\sqrt{D_m}+\tfrac12\log(3y)<3L/2.
\end{equation}
Modified heights $2L,6L$ suffice. The logarithmic estimate now uses
\begin{equation}
 C_0=1.4\cdot30^7\cdot512\cdot16\cdot2.4\cdot144<5\cdot2^{54}-10.
\end{equation}
Write $B_0=1+\log(2T)$ and $B_e=1+0.7(e+1)$. In each finite layer, short-step pivot heights satisfy $X<(2E+37)\log2$ by \eqref{cut}. Starting with a common height bound $U$ after the forced steps, update (now using height, not its binary exponent)
\begin{equation}
 (u,v)\longmapsto(v,5\cdot2^{54}B_e u^2v^2).
 \label{heightupdate}
\end{equation}
The extra ten in the coefficient covers $X+L$ as needed. At general $T$, each step's coefficient is multiplied by $\max(1,B_0/B_e)$. The arithmetic bounds are shown in Table~\ref{tab:growing}.
\begin{table}[h]\centering\small
\caption{Bounds in the growing-weight argument. The last value is below $2^t$ times the indicated power of the multiplier.}\label{tab:growing}
\begin{tabular}{rrrrrr}\toprule
Runs&$e$&$U$&Updates&Power $s$&$t$\\\midrule
3&447&1640&2&3&301\\
3&1152&4330&3&9&933\\
3&3072&10800&4&25&2704\\
3&7680&1150&5&69&6857\\
4&3200&12640&4&25&2722\\
4&9000&35040&5&69&7898\\
4&25000&78440&6&189&22545\\
4&56000&914&7&517&52273\\\bottomrule
\end{tabular}
\end{table}
With $d=10$ and 16 for the two respective families, every row satisfies $t+64<e$, $dt<(d-1)e$, and $2ds<(d-1)e$. These are checked integer inequalities. Because $B_0>e/2$, the function $T^{1-1/d}/B_0^s$ increases within each range. The same final contradiction therefore holds with the transverse bounds
\begin{equation}
 \max(2^{64},T^{1/10})\quad\text{for three runs},\qquad
 \max(2^{64},T^{1/16})\quad\text{for four runs}.
\end{equation}
Importantly, $T$ always means the original terminal height. It is not updated as the algorithm moves between pivots. These families include addresses with increasing remaining weights, not merely a fixed finite collection of rays.

\subsection{How the finite certificates work}
The finite part of the proof uses an exact lattice comparison developed in the earlier lattice papers \cite{HeffernDec,Heffern268} and in the five-author double-mesh work \cite{Fang}. In a determinant-one interval with endpoint labels $m,n$ and coefficients $a,b$, the chord excess over the true $F$ is bounded by
\begin{equation}
 0\le aF(U)+bF(V)-F(aU+bV)
 \le\frac{16\min(a,b)}{D_mD_n}.
\end{equation}
This follows from the two supporting slopes of \eqref{chord}: rationalizing their difference from the chord gives the ratio of $n+\sqrt{n^2-4/9}$ to $n+\sqrt{n^2-4m^2/D_m}$ and the bound $16/(D_mD_n)$. The radicands differ by $16/(9D_m)$; the product of their radical sum and the smaller full expression is at least $n^2$. Apply also the exchanged endpoint bound.

The stopping choice \eqref{cut} bounds the scaled excess by one eighth of the address denominator; the same conclusion holds under $D_mD_n(q+s)\ge128S$ in a denominator-weighted mesh. Round scaled heights to nearest integers $d_i$ using directed bounds so that rounding is certified. For a proposed equality between two intervals, combine shared endpoint coordinates into a signed vector $z$. Its address displacement is nonzero (otherwise it is the same site). The graph lattice consists of
\begin{equation}
 (w_1z_1,\ldots,w_nz_n,\sum_i d_i z_i),
 \qquad w_i=1\text{ or }q_i
 \label{graphlat}
\end{equation}
where each $q_i$ is an endpoint denominator and we choose the weighting appropriate to the sweep. The norm of any candidate is strictly below $8H^2$ (squared), from the denominator bound and the two rounding and interpolation budgets. The squared lattice volume, computed by maximal minors, is
\begin{equation}
 V=\left(\prod_i w_i\right)^2+\sum_j\left(d_j\prod_{i\ne j}w_i\right)^2.
\end{equation}
Given $n$ independent integer lattice rows, let $P$ be the product of the largest $n-1$ squared lengths. If $V\ge8H^2P$, any nonzero vector shorter than the cap would extend to an independent collection with $n-1$ of these rows; Hadamard's bound would contradict the lattice volume. Reduction is a means of proposing rows, not a source of proof. Membership, full rank, and comparison are exact integers.

For near intervals there may be short rows of zero address displacement. Check an integer unimodular basis transformation and compute leading Gram determinants $G_j$, with $G_0=1$. If the first $t$ rows have zero displacement, require
\begin{equation}
 G_{j+1}\ge8H^2G_j\qquad(t\le j<n).
\end{equation}
A vector of nonzero displacement has its last nonzero basis coefficient past the first $t$; projecting away the preceding rows establishes the squared-length bound. This handles coincident endpoints without treating a repeated description of the same fraction as a collision. Cases not accepted by either test require exact bounded enumeration. Exact positive primitive weights and both signed budgets must be respected.

The finite tests underlying Theorem~\ref{thm:runs} are reported in the research archive through the current checkpoint:
\begin{table}[h]\centering\small
\caption{Finite ladder coverage (different caps, hence not disjoint contributions to a single initial rank).}\label{tab:finite}
\begin{tabular}{rrrrrr}
\toprule $E$&Summed depth&Extra cells&Intervals&Comparisons&Projection\\\midrule
7680&0&0&144&10440&0\\
3072&1&0&2057&285912&1317\\
1152&2&64&903&233488&1975\\
56000&0&0&12&78&0\\
25000&1&0&755&8994&388\\
9000&2&0&615&37942&857\\
3200&3&6&130&8515&290\\\bottomrule
\end{tabular}
\end{table}
Across the 585,369 comparisons, 580,542 passed the direct volume test, 1,198 required one dropped zero-displacement row and 3,629 required two. An independent arithmetic audit covered 35,614 comparisons with full coverage accounting, all contacts and fallback batches. The replay regenerates the production checks rather than using a receipt hash as a proof. No second full production sweep was reported in this stage. The supplementary archive contains the exact mesh selections and corresponding replay packages; the analytic proof relies on these reported finite predicates with the independent verification scope stated above.
\subsection{All-level shear and initial-run isometries}\label{sec:kepler-shears}

Increasing $q$ by $hp$ inserts $h$ zeros before every one, directly from their positions $\lceil iq/p\rceil-1$. For $p$ odd, even $q$, a replacement by $2k$ shifts the ends of each floor band by even quantities and adds $k$ odd columns per band. Thus $E(p,q+2kp)=E(p,q)+k$. For $p,q$ both odd, four zeros before each one preserve every original circular alternating state. A zero changes $(s,S)$ to $(-s,-S)$, a one to $(s,2-S)$; summing changes of $sS$ around the word gives $\sum_{\varepsilon=1}sS=\sum_{\varepsilon=1}s=1$ by the complementary even-count parity sum. Hence $J(p,q+4pn)=J(p,q)+2n$.

Use the genuine generators $X=B,Y=EB$ and let $f(n)$ be trace divided by three with $Y$ replaced by $(X^4)^nY$. At 3, $X^2=Y^2=-I$ and $XY+YX=0$; $X^4=I+3D_0$ with $D_0\equiv xX\pmod3$. Expand the matrix exponential in the $p$ insertions. A Taylor term of degree $j$ has valuation at least $j-v_3(j!)$ after trace division by 3: its leading product still has an odd number of $Y$ letters and has trace zero modulo 3. Because \eqref{eq:avg-even9}--\eqref{eq:avg-odd9} and the shear laws give a unit slope times 3, $f(n)=f(0)+3b n+9G(n)$ with $b$ a 3-adic unit and $G$ a restricted integral power series. Thus
\begin{equation}
 v_3(f(n')-f(n))=1+v_3(n'-n).
 \label{eq:avg-shear}
\end{equation}
Every normalized residue ball is covered bijectively. Swapping letters handles an odd complementary count; two-zero shears give both nonzero residues modulo 3 on alternate parities. Different families still require real alignment, rather than being automatically separated.

For fixed separate shear families on a common actual start, diagonalize $X=\operatorname{diag}(Q_x,Q_x^{-1})$ and write
$Y=\left(\begin{smallmatrix}u&1\\uv-1&v\end{smallmatrix}\right)$ with $u=3(Q_xy-c)/\sqrt{9x^2-4}$, $v=3y-u$ and $uv=9x^2/(9x^2-4)>1$. Grouping into $p_i$ blocks gives a positive Laurent polynomial $F_i(Z)$ with exponents $-p_i,-p_i+2,\ldots,p_i$ and leading coefficient $\alpha_i=u^{p_i}Q_x^{q_i-p_i}/3$. The shear labels are $F_i(Q_x^{4n})$. Put $C_i=F_i(1)/\alpha_i$. A coincidence implies the finite list
\begin{equation}
 1/C_1\le(\alpha_1/\alpha_2)Q_x^{4(p_1n-p_2m)}\le C_2.
\end{equation}
For each integer difference $k=p_1n-p_2m$, parameterize its nonnegative solutions as $n=n_0+(p_2/g)j$, $m=m_0+(p_1/g)j$ with $g=\gcd(p_1,p_2)$ and $j\ge0$. Substitution gives one Laurent equation $P(Q_x^{4j})=0$. Its leading exponents agree but the coefficients differ when $p_1\ne p_2$, by their norms $(9x^2/(9x^2-4))^{p_i}$ for $3\alpha_i$; if $p_1=p_2$, equality means the identical address and is deduplicated. A nonzero polynomial has a finite positive root bound by dividing the sum of lower-coefficient magnitudes by its leading magnitude. Alternatively multiply its denominator-cleared polynomial by the conjugate polynomial and factor over the rationals. Only $Z=1$ or factors $Z^2-HZ+1$ with $H=Q_x^{4j}+Q_x^{-4j}$ can occur; test the original equation exactly. Along a line, \eqref{eq:avg-shear} gives at most one matching ternary index at any precision whenever the normalized slope difference $b_1p_2/g-b_2p_1/g$ is a unit. The real root bound and a sufficiently long index period then give a finite interval certificate. Degenerate slopes still have the polynomial test. These are unbounded two-family procedures on the specified common starting frame.

The varying initial catenary run is a different parameter: hold the word fixed and replace its phase variable $t$ by $tQ_c^{4n}$. For odd $q$, the trace filtration and the actual starting-pair change $x_n\equiv x-3cyn, y_n\equiv y+3cxn\pmod9$ prove \eqref{eq:avg-shear} again. For even $q$, $P_0$ is independent of $t$, and the first varying coefficient has the form $A t^2+B t^{-2}+C$ with $A\equiv(-1)^{q/2}QE$, $B\equiv-A\pmod3$. Since $t^4\equiv-1\pmod3$, the degree-one and degree-three Taylor brackets gain one factor of 3. The complete expansion is
\begin{equation}
 f(n)=f(0)+27(a_1n+a_2n^2+3G(n)),\qquad a_2\equiv2(-1)^{q/2}xyE(p,q)\pmod3 .
\end{equation}
Here $G$ is restricted integral and the coefficient $a_1$ is recovered from $f(0),f(1),f(2)$ modulo 81. When $a_2$ is a unit, contraction of the derivative gives a unique critical point $n_*$; factoring the expansion about it and taking the square root of the unit $1+3H(n)$ gives an onto isometric coordinate $\theta$ and exact form $f(n)=f(n_*)+27A\theta(n-n_*)^2$. If $a_2=0$ mod 3 but $a_1$ is a unit, the scale-27 family instead has a linear isometry. When both vanish a deeper branch remains. For paired synchronized words apply the same criteria to the difference of their functions, using the actual linear or quadratic coefficients. The replay includes 1,297 odd isometries, 472 quadratic, 152 scale-27 linear, and 79 deeper even-word controls; 2,673 of 4,291 tested opposite-word pairs were excluded for every synchronized initial-run index. This is not an exclusion of arbitrary independent word continuations.

\addedfig{v3_word_maps.pdf}{Inserting four zero letters before each one changes the Farey word itself; advancing the initial catenary while retaining the continuation word is a different operation. The two local normal forms are calculated from the actual respective starting matrices.}{fig:kepler-word}

\clearpage
\section{Unbounded Kepler families III: joint moving references and actual returns}
\subsection{A criterion that does not fix the reference in advance}
The preceding bound uses the reference selected by the run. Instead, choose a reduced reference $R_i=(r_i,s_i)$ for each proposed terminal $P_i=(p_i,q_i)$ at common height $T>T_0$. Define its transverse weight
\begin{equation}
 b_i=|\det(R_i,P_i)|>0,\qquad w(r,s)=(963s+801r)/1000.
\end{equation}
Set $w(0,1)=2$ for the root exception. By \eqref{lengthbound}, $F(R_i)<w(R_i)$.
\begin{theorem}[Joint reference exclusion]\label{thm:joint}
Two distinct addresses with common height $T>T_0$ cannot have reduced references satisfying
\begin{equation}
 5\cdot2^{54}(1+\log(2T))\max(b_1,b_2)w(R_1)^2w(R_2)^2\le T.
 \label{joint}
\end{equation}
The comparison is valid for either orientation of each actual side.
\end{theorem}
\begin{proof}
Each terminal must lie in the canonical wedge of its chosen reference on the relevant side. Otherwise the determinant-one spacing between reference and insertion parent gives $b_i\ge q_i/s_i$, incompatible with \eqref{joint} and \eqref{lengthbound}. The canonical weights therefore exist, with second weight $b_i$. In that frame the long-run product is at least $T/b_i-3F(R_i)$, as in \eqref{twocriterion}. Use the sharper height estimates of Chapter 4 and the nonvanishing proof based on \eqref{cohnorder}--\eqref{traceleading}. For the root $0/1$ use $2L,12L$ rather than $2L,6L$; replacing its bound by $w=2$ covers the difference. The Matveev exponent is at most $C_0(1+\log(2T))w(R_1)^2w(R_2)^2$. The factor in \eqref{joint} exceeds $C_0$ by more than ten, giving enough slack for $3F(R_i)$ on each side. Both support errors are then too small. This proves the assertion without requiring the references themselves to lie within a pre-certified small set.
\end{proof}

A useful uniform consequence is obtained when each terminal has a reference of denominator at most $J(T)$ and satisfies
\begin{equation}
 b_i\bigl(2^{59}(1+\log(2T))+10\bigr)(1.77J(T))^4\le T .
\end{equation}
These terminals are mutually distinct at every height, combining the previous base with the upper-half-line argument. For instance, above $2^{447}$ one may take $J(T)=T^{1/8}$ and $b_i\le T^{1/3}$. The required inequality holds at the lower endpoint and improves thereafter. No bound on the number of turns of the reference word is required. The family remains restricted by its small determinant relative to a reference.

\subsection{The reference list is finite and often unique}
For $T_0<T\le2^{460}$ condition \eqref{joint} implies
\begin{equation}
 \max(b_1,b_2)s_1^2s_2^2<T/2^{63},\qquad s_1s_2<2^{199}.
\end{equation}
In particular, for $x=p/q$ each eligible reference satisfies
\begin{equation}
 |sx-r|<2^{-62}/s^2.
 \label{tiny}
\end{equation}
If two different references have denominators $s\le t$, then their determinant is a nonzero integer. Thus
\begin{equation}
 1\le|rt-sr'|<2^{-62}(t/s^2+s/t^2),
 \qquad t>2^{61}s^2.
\end{equation}
This gives at most three individually eligible references for each terminal, since a fourth would exceed $2^{427}$. At most six joint pairs can fit the product bound. The approximation \eqref{tiny} falls under the usual continued-fraction convergent criterion, giving an exhaustive list. It does not prove that one of the candidates succeeds.

For a fixed reduced reference $R=(r,s)$ with all ordinary continued-fraction quotients at most $2^{22}$, and a complete primitive region
\begin{equation}
 1\le |\det(R,P)|\le2^{28}\sqrt T,
\end{equation}
no other reference can satisfy \eqref{joint}. Indeed for another reduced reference $(a,t)$, $e=|tr-as|$ satisfies $e/s\ge1/((2^{22}+2)t)$ by the extremal property of continued fractions. The determinant inequality gives $t\le\sqrt{T/2^{63}}$. From $q>T/1.77$ we get $tb/q<1/2$, and therefore
\begin{equation}
 |tp/q-a|\ge(e-tb/q)/s\ge e/(2s)>2^{-24}/t,
\end{equation}
incompatible with \eqref{tiny}. This proves uniqueness of the reference in the \emph{criterion}, without asserting uniqueness of the Markov label independently of that criterion.

\subsection{Relocating a return on a specific Kepler word}
To connect the moving reference argument to the modular constructions, keep the actual ordered pair of Cohn matrices $A,B$ and half-word matrices $C,D,E$ (products of continued-fraction digit matrices). For digit $d$ let $J_d=\left(\begin{smallmatrix}d&1\\1&0\end{smallmatrix}\right)$. The root state is $(J_1^2,J_2^2,J_1^2J_2^{-1},J_1,J_1^2)$. The two insertion moves are
\begin{align}
 L(A,B,C,D,E)&=(A,AB,C,E,AD),\\
 R(A,B,C,D,E)&=(AB,B,E,D,ABA^{-1}C).
\end{align}
These two letters denote insertion moves in this subsection, not the red and blue physical edges in Chapter 2. The ordered half rows are recovered from the first row of $J_2(J_1^2)^{-1}E$. The matrix powers on a retained pivot of label $m$ satisfy
\begin{equation}
 A^n=U_{n-1}(3m/2)A-U_{n-2}(3m/2)I,
\end{equation}
where $U_{-1}=0,U_0=1$ and $U_n(3m/2)=3mU_{n-1}(3m/2)-U_{n-2}(3m/2)$. The same form applies on the other wing after conjugation by the fixed matrix. When the companion matrix has order dividing $n$ modulo the selected modulus, a block of $2n$ moves restores the entire ordered state. This is a statement at that particular retained site.

For each original mesh cell one can record complementary exponents to its local return periods along the Euclidean word, then append these in reverse order to restore the root state. Pad with full root periods so the appended runs end on the prescribed side. This restores the full matrix and half-row residues modulo $5\cdot9\cdot13\cdot37\cdot61=1,320,345$; return lengths divisible by 24 preserve address residues modulo 24. It does not make two integer labels equal. Inserting a variable number $j$ of periods of length $m_*$ at an earlier position with retained reference $R$ on the actual word changes the terminal by
\begin{equation}
 P(j)=P_*+jm_*|\det(R,P_*)|R.
 \label{shift}
\end{equation}
The determinant with $R$ stays fixed by bilinearity. All columns are primitive because each insertion has determinant one. This gives an unrestricted positive return progression with known transverse weight. Move the variable return earlier in its own prescribed word, rather than attempting to identify two different curves by a fit.

In the current computational construction, in each of $75,908$ original cells select the last eligible newly created pivot of denominator at most $2^{63}$ and verify that it lies strictly in the cell. For the complete region on both sides of these pivots, the determinant allowance is
\begin{equation}
 1\le |\det(R,P)|\le247162132932883601904332152163598922864.
 \label{bigB}
\end{equation}
The integer bound comes from the explicit sufficient condition
\begin{equation}
 (5\cdot2^{54})\,316\,(247162132932883601904332152163598922864)
              (1.77\cdot2^{63})^4 < 11\cdot2^{444}.
\end{equation}
Since the right side equals $T_0$ and $1+\log(2T_0)<316$, the monotonicity of $T/(1+\log(2T))$ proves the upper-height part of mutual distinctness over the entire union. Below $T_0$ the inherited initial certificate applies. Center rays themselves lie below it. The uniform determinant allowance exceeds $2^{127}$; it may grow with height by the factor $(T/T_0)^{249/250}$ since $1+\log(2T)>250$. The quantitative theorem is independent of the modular allocation hypotheses.

In the reported reconstruction, the variable return moved earlier in $75,881$ cells and remained at its original position in 27. It selects $37,045$ left and $38,863$ right retentions; all four modular seed choices at each position were checked, using actual Euclidean words, companion powers and exact determinants. This is a way of locating admissible unbounded regions in every original sector. It is not a claim about every point within those sectors.
\begin{figure}[h!]\centering
\includegraphics[width=\linewidth]{figures/Pass36_Returns_v36.pdf}
\caption{Current relocated-return comparison. The two coordinates of the terminal come from the original Farey word. Choosing an earlier retained reference changes the family, while leaving the indicated determinant fixed along the inserted return. The certificate reaches unbounded subregions but does not fill the angular complement.}
\end{figure}
\subsection{Synchronized Kepler return readings at ramified primes}
\label{sec:returnvaluation}
We now transport the characteristic arithmetic along actual Vieta catenaries, in the Kepler red placements that give the return-word quotient identity. This section proves a necessary noncoincidence modulo the odd discriminant, not an identification of two hypothetical words merely because their central label is equal.

\subsubsection{Integer catenary motion and a ramified phase}
For a fixed central $M$, begin with the companions $(a_0,b_0)=(a,b)$ and advance
\begin{equation}
 (a_{n+1},b_{n+1})=(b_n,3Mb_n-a_n).
 \label{eq:advance}
\end{equation}
Inverse motion is allowed for negative integer $n$. The primed pair advances independently at the same indices. Set $\mathfrak d=9M^2-4$, $H_n=3Ma_n-2b_n$ and likewise $H'_n$. The exact Pell norm and matrix motion are
\begin{align}
 H_n^2-\mathfrak d a_n^2&=-4M^2,\\
 \binom{a_{n+1}}{H_{n+1}}&=\begin{pmatrix}3M/2&-1/2\\-\mathfrak d/2&3M/2\end{pmatrix}
 \binom{a_n}{H_n}.
 \label{eq:Pellmatrix}
\end{align}
Let $p^e\Vert\mathfrak d$ be an odd prime power, necessarily $p\ge5$ and $p\nmid M$. Choose $\sigma=1$ for the factor $3M-2$, $\sigma=-1$ for $3M+2$. For signed coordinates $A_n=\sigma^n a_n,V_n=\sigma^n H_n$, the matrix $B$ is $\sigma$ times the displayed matrix. Its determinant is one; $N=B-I$ satisfies
\begin{equation}
 N^2=2(\sigma\,3M/2-1)B .
 \label{eq:nilpot}
\end{equation}
In the $p$-local integers this is divisible by $p^e$ in every entry. Modulo $p$ its upper-right entry $-\sigma/2$ is a unit, all other entries zero. By binomial expansion, $B^p\equiv I+pN\pmod {p^2}$ since all middle coefficients are divisible by $p$ and $N^p$ is divisible by $p^{\lfloor p/2\rfloor}$. Inductively, for $p\nmid v$ and $k\ge0$,
\begin{equation}
 B^{p^k v}\equiv I+p^k vN\pmod {p^{k+1}} .
 \label{eq:matrixlift}
\end{equation}
The case $k=0$ follows by $N^2\equiv0\pmod p$ and negative indices by inversion. The second row of $B$ is $(0,1)$ modulo $p^e$, so the $H$-signature after signing is invariant modulo $p^e$.

For two actual pairs sharing $M$, choose the unique $\varepsilon_p\in\{1,-1\}$ such that $H'_0\equiv\varepsilon_p H_0\pmod {p^e}$ (they are unit roots of the same square). Then $V'_n\equiv\varepsilon_p V_n\pmod{p^e}$ throughout. Define
\begin{equation}
 d_p=\nu_p(a'-\varepsilon_p a),\qquad S_n=A'_n+\varepsilon_p A_n.
\end{equation}
For distinct least parents $d_p$ is finite. Factoring the norm difference and using the unit complementary $V$-sum gives exactly
\begin{equation}
 \nu_p(V'_n-\varepsilon_p V_n)=e+\nu_p(A'_n-\varepsilon_p A_n)+\nu_p(S_n).
 \label{eq:Valnorm}
\end{equation}
At $n=0$ the second-coordinate difference is divisible by $p^{e+d_p}$. The first-coordinate valuation remains $d_p$ after any simultaneous integer power of $B$, because the upper-left coefficient is a unit modulo $p$, and the second-coordinate difference has strictly higher valuation. Apply \eqref{eq:matrixlift} to $(S_n,V'_n+\varepsilon_p V_n)$, whose second coordinate is a unit. For all $s\ne0$,
\begin{equation}
 \nu_p(S_{n+s}-S_n)=\nu_p(s),\qquad
 \nu_p(V'_n-\varepsilon_p V_n)=e+d_p+\nu_p(S_n).
 \label{eq:isometric}
\end{equation}
Thus $n\mapsto S_n$ modulo $p^j$ is a bijection on residues modulo $p^j$; it preserves the exact valuation of index differences. All congruences of the $V$-difference modulo $p^{e+r}$ occur everywhere if $r\le d_p$, or in precisely one class modulo $p^{r-d_p}$ if $r>d_p$. For a first full lift with $r=d_p+e$, its explicit index solves
\begin{equation}
 n\equiv\frac{2\sigma(a'+\varepsilon_p a)}{H'_0+\varepsilon_p H_0}\pmod{p^e}.
 \label{eq:firstindex}
\end{equation}
The denominator is a $p$-adic unit. This rule derives the actual matching indices at every precision from the actual initial site; it is not a finite periodicity estimate.

Combining the odd part $\mathfrak d_o$ of $\mathfrak d$ gives a single class of matched signed $H$ readings modulo $\mathfrak d_o^j$ with period
\begin{equation}
 P_j=\prod_{p^e\Vert\mathfrak d_o}p^{\max(0,(j-1)e-d_p)}
 >\frac{3\mathfrak d_o^{j-1}}{2M},\qquad j\ge2,
 \label{eq:period}
\end{equation}
for genuine competing maximal triples. Indeed $\prod p^{d_p}\mid a'^2-a^2$ and $a'^2-a^2<2M/3$ by descent. A pair of different matching stops must have index separation a multiple of $P_j$. At $j=2$ the forbidden short separation grows linearly in $M$ (with the odd part divided by 32 for even Markov $M$); at larger $j$ the exponent is $2j-3$. The existence of one matching class is also important: it shows that a single simultaneous high-precision congruence by itself cannot be treated as a contradiction. Figure~\ref{fig:phase} shows ordinary shifted same-catenary controls, not a hypothetical actual pair of distinct maximal triples.

\addedfig{pass18_ramified_phase_figure.pdf}{A ramified phase lift on a genuine shifted $M=5$ catenary control. Each extra digit selects exactly one lift of the permitted index class. Combining the two primes enlarges the spacing multiplicatively. This is an illustration of \eqref{eq:isometric}, not a discovered collision at 5.}{fig:phase}
\clearpage

\subsubsection{The exact red-placement law}
In the author's Kepler registration use the address $U$ for the wing and let $\Phi$ exchange B and O. The two odd and two even return words are
\begin{align}
 W_s(U)&=\Phi(U)^{-1}B(OB)^sU,& X_s(U)&=\Phi(U)^{-1}O(BO)^sU,\\
 Y_s(U)&=U^{-1}(BO)^sU,& Z_s(U)&=U^{-1}(OB)^sU.
 \label{eq:actualwords}
\end{align}
This is the physical word convention of the author's Meridian analysis: inverse reverses letters; words are composed with their prescribed attachment at the starting sites. In the red placement these returns compare $R_n=3a_n b_n-M$, with $n$ here the negative of the index for a catenary whose previous companion is $b$. A walk of $\ell=2s+1$ or $2s$ consecutive alternating middle letters gives the corresponding red placement, and the reverse gives its inverse. The recurrence certifies divisibility of each red increment by $3U_{|\ell|-1}(3M/2)$; explicitly write $a_n,b_n$ by the two exponential solutions of \eqref{eq:advance}, multiply, and subtract at $n+\ell,n$. The numerator after subtraction is proportional to $Q_M^{\ell}-Q_M^{-\ell}=(Q_M-Q_M^{-1})U_{\ell-1}(3M/2)$; equivalently the Chebyshev companion identity $C_M^\ell=U_{\ell-1}(3M/2)C_M-U_{\ell-2}(3M/2)I$ with $C_M=\left(\begin{smallmatrix}3M&-1\\1&0\end{smallmatrix}\right)$ gives the same integer quotient. The known return congruence applies within either wing separately, not automatically between the two wings.

For the new valuation calculation, it is useful to define $B^x$ continuously for $x\in\mathbb Z_p$, as the limit of $B^n$ for integer $n$ approaching $x$, justified by \eqref{eq:matrixlift}. This is a local arithmetic half-phase rather than a new real tree site. Let $q_p$ be the root congruent to 2 modulo $p$ of $q_p^2=2+3\sigma M$; elementary simple-root lifting provides it. The identity $(B+I)^2=(2+\operatorname{tr}B)B$ gives
\begin{equation}
 B^{1/2}=(B+I)/q_p .
 \label{eq:halfB}
\end{equation}
Both sides commute and square to $B$; both reduce to $I+N/2$ modulo $p$, so their sum is invertible and their difference vanishes. Thus
\begin{equation}
 A_{n+1/2}^2=\frac{(A_n+A_{n+1})^2}{2+3\sigma M}
             =\sigma a_n b_n-\frac{M^2}{2+3\sigma M}.
 \label{eq:half}
\end{equation}
To obtain the latter equality use $A_{n+1}=\sigma^{n+1}b_n$ and the original Markov equation. Taking the difference between the two actual pairs,
\begin{equation}
 R'_n-R_n=3\sigma(A_{n+1/2}'^2-A_{n+1/2}^2).
 \label{eq:redhalf}
\end{equation}
In particular its valuation is $d_p+\nu_p(S_{n+1/2})$, so the red match is exactly the half-step version of the discriminant match at one ramified prime-power factor less. This relates the actual red-word readings to the phase law.

\begin{theorem}[Uniform quotient separation]\label{thm:quotient}
For any synchronized nonzero arc length $\ell\in\mathbb Z$ and actual distinct least parents, the signed difference of red increment quotients satisfies
\begin{equation}
 \nu_p\left(\frac{(R'_{n+\ell}-R'_n)-(R_{n+\ell}-R_n)}{3U_{|\ell|-1}(3M/2)}\right)=d_p
 \label{eq:quotval}
\end{equation}
for each odd prime dividing $9M^2-4$, independently of the actual position $n$ and length. At hypothetical repeated maximal sites its gcd with the odd discriminant is less than $2M/3$.
\end{theorem}
\begin{proof}
Let $E_x=A'_x-\varepsilon_p A_x$ and $S_x=A'_x+\varepsilon_p A_x$. The previous invariance and isometry extend by $p$-adic continuity to the half-index. If $k=\nu_p(\ell)$, then the $E$-coordinate changes by a quantity of valuation at least $d_p+k+1$ by \eqref{eq:matrixlift}: the first diagonal entry of $N$ vanishes mod $p$ and its other input difference has valuation at least $d_p+e$. The $S$-coordinate has change of valuation exactly $k$. Subtracting their products at $x=n+1/2$ and $x+\ell$ gives two terms, $E_x(S_{x+\ell}-S_x)$ of valuation $d_p+k$, and $(E_{x+\ell}-E_x)S_{x+\ell}$ of strictly higher valuation. Identity \eqref{eq:redhalf} gives the assertion for the numerator. The upper-right entry of $B^{|\ell|}$ is $-\sigma^{|\ell|}U_{|\ell|-1}(3M/2)/2$; its valuation is $k$ by \eqref{eq:matrixlift}. Dividing yields \eqref{eq:quotval}. The product of the prime powers $p^{d_p}$ divides $a'^2-a^2<2M/3$ for genuine maximum parents, which proves the gcd claim.
\end{proof}
Since $\mathfrak d_o>2M/3$, equality of the two normalized red increments modulo $\mathfrak d_o$ at any one synchronized actual return placement would immediately contradict a supposed collision. However, the standard within-wing identity for each return only grants divisibility by its own Chebyshev modulus; at ramified primes that modulus has valuation $\nu_p(\ell)$, so such congruences are entirely compatible with the spacing of the red phase classes. The extra normalized factor in \eqref{eq:quotval} is not a consequence of composition of the already known within-wing congruences. The theorem isolates a precise further condition for the Kepler bridge approach and does not assert that condition has been forced by equality of the central label.

In the control replay, 260 prime/site pairs supplied 2,080 ramified isometry checks, 260 explicit first lifts and 136 complete residue-class counts, together with 4,160 exact integer return quotient tests in both directions (lengths 1--8, all four parity/direction types). All checks passed; controls are genuine shifted catenary pairs, not alleged recurrent maxima. The parallel verifier has used variants of the red quotients to reconstruct both original parent equations. That computational work is separate from the distinct-label deficit and is not an additional global certificate in this paper.

\subsection{Kepler returns: physical origin, real gap, and local residues}\label{sec:avg-return}
We now hold the entire $M$-hosted Vieta catenary fixed. The normalized return formulas concern actual red placements in the four words $W_s(U),X_s(U),Y_s(U),Z_s(U)$ defined in the preceding subsection (odd middle lengths $2s+1$ and even middle lengths $2s$ respectively); the other wing has $U'$ in place of $U$. We do not infer any cross-wing equality from separate within-wing periodicities.

Let $(a_n,b_n)$ be consecutive catenary readings, with $(a_{n+1},b_{n+1})=(b_n,3Mb_n-a_n)$, and put $R_n=3a_nb_n-M$. For $C=\left(\begin{smallmatrix}0&1\\-1&3M\end{smallmatrix}\right)$ write $C^\ell=uC+vI$, where $u=U_{\ell-1}(3M/2),v=-U_{\ell-2}(3M/2)$ for positive $\ell$ and extend by the same recurrence for negative $\ell$. Since $u^2+3Muv+v^2=1$,
\begin{equation}
 \frac{R_{n+\ell}-R_n}{3u}=u(3M b_n^2-2a_nb_n)+v(b_n^2-a_n^2).
 \label{eq:avg-red-quot}
\end{equation}
This exact integer quotient follows by expanding the product of the two coordinates of $(uC+vI)(a_n,b_n)$.

\subsubsection{A single residue reconstructs the physical origin}
Set $m=M/\rho$ with $\rho=\gcd(M,2)$; this is the odd part for a genuine Markov number. At every placement modulo $m$, $C$ is a signed quarter-turn. The return residues in \eqref{eq:avg-red-quot}, for either direction and any nonzero length, belong to
\begin{equation}
 \mathcal S_M(a,b)=\{2ab,-2ab,2a^2,-2a^2\}\pmod m.
 \label{eq:avg-return-spectrum}
\end{equation}
Odd returns use the first pair, even returns the second. This is true with independent lengths and placements on the two wings. For $M>2$ the four residues are distinct and all units. In fact a single residue $z$ determines the original sorted physical parents. Divide by 2 modulo $m$ to get $x\in[0,m)$; if $M$ is odd put $t=\min(x,m-x)$, if even take the odd representative of $\{x,m-x\}$ (both physical parents are odd). The inverse obtains $t=ab$ or $t=a^2$. The ranges are disjoint:
\begin{equation}
 M/3<ab<M/2,\qquad 0<a^2\le2(M+1)/15\quad(M\ge13),
\end{equation}
by $o=3ab-M\in(0,M/2)$ and \eqref{eq:avg-envelope}. The $M=5$ readings are $2,1$. If $t$ is in the product range, compute $o=3t-M$ and
\begin{equation}
 a^2=\frac{Mo-\sqrt{M^2o^2-4t^2}}2,\qquad
 b^2=\frac{Mo+\sqrt{M^2o^2-4t^2}}2.
\end{equation}
Otherwise take $a=\sqrt t$ and the smaller root $b=(3Ma-\sqrt{(3Ma)^2-4(a^2+M^2)})/2$. Validate genuine integer physical readings. Therefore distinct physical origins at a common $M$ have \emph{disjoint} full spectra, even across different return parity types. A single equality of their normalized quotients modulo $m$ along any chosen returns would contradict this theorem; it still must be forced by some actual connecting word.

At an odd prime power dividing $m$, the ratio $b/a$ is a square root of $-1$. After dividing by two the local spectrum is $a^2$ times the four fourth roots of unity. Two local spectra intersect iff they are equal, iff $a'^8\equiv a^8$. For fixed $z$ in the first spectrum the four gcds of $m$ with the differences from the second spectrum are pairwise coprime (the four roots are distinct modulo every odd prime). Their product is exactly
\begin{equation}
 \prod_{z'\in\mathcal S_M(a',b')}\gcd(m,z-z')=\gcd(m,a'^8-a^8).
\end{equation}
Multiply the four differences modulo $m$ to obtain this equality. All four blocks are proper for genuinely distinct origins. At $p\equiv5\pmod8$ the even-return residues after division by two are squares while the odd-return ones are nonsquares, because $b/a$ is a nonsquare fourth root of unity. Any cross-parity matching block thus contains only primes $1\pmod8$. These are restrictions on the prime allocation, not a forced equality at any block.

For $p^e\Vert M$ odd, $-C^2=I-3MC$ implies $v_p(U_{|\ell|-1})=0$ for odd $\ell$ and $e+v_p(\ell/2)$ for even $\ell$. Across locally sign/swap-aligned wings whose parent-coordinate discrepancy has valuation $r\ge1$, the first-order difference of any homogeneous quadratic with unit value has exactly valuation $r$: reduction of the Markov equation forces the discrepancy vector to be a nonzero scalar multiple of the isotropic parent vector modulo $p$. Applying to \eqref{eq:avg-red-quot} after removing its indicated common period factor proves that the signed normalized difference has exactly valuation $r$ at all synchronized placements (reverse direction for a swap). This matches the earlier discriminant-prime law, but concerns primes of the maximum itself. Exact controls include 6,264 valuation checks. In the inverse theorem 420 actual residues were decoded, with 208,164 exhaustively tested low-label residue candidates returning precisely the independent genuine triples.

\addedfig{v3_spectrum.pdf}{The full four-residue Kepler spectrum. Either return parity recovers the original physical parent pair by its distinct allowed interval. Matching residues across two genuine rival wings is impossible even if the signs, lengths, and parity types differ.}{fig:v3-spectrum}

\subsubsection{Real separation for three types of readings}
Write $L=\ln Q_M$ and $a=f_M(c)$, $b=f_M(1-c)$, $0<c<1/2$. For actual integer indices, the original catenary definition gives
\begin{equation}
 f_M(x)=\frac23\coth L\cosh(xL),\qquad
 R_n=\frac23\coth^2 L[\cosh(2|n+1/2-c|L)+\operatorname{sech}L].
 \label{eq:avg-real-red}
\end{equation}
For a second physical phase $d>c$, the distance between any two absolute exponent positions of the same type is at least $d-c$: among their integer translates and reflections the three eligible minima are $d-c,c+d,1-c-d$. The logarithms of both positive functions have increasing positive derivatives for $x>0$, respectively $L\tanh(xL)$ and $2L\sinh(2xL)/(\cosh(2xL)+\operatorname{sech}L)$. Thus among all independent indices the least ratio of larger to smaller raw readings is exactly $a'/a$; among red readings it is exactly $o/o'$ (attained at the two original predecessors). At $x=1/2-d$ the latter derivative exceeds $4L/3$ for $M\ge13$: $z=\cosh(2xL)\ge7/5$ from $o'\ge1$, $\eta=\operatorname{sech}L\le1/19$, and $9(z^2-1)>4(z+\eta)^2$. Therefore the red ratio is at least $o/o'>(a'/a)^{4/3}$, giving relative separation $>4/(3a)\ge(4/3)\sqrt{15/[2(M+1)]}$.

For mixed raw/red readings on the same host let $d_2=\min(2d,1-2d)$. Equation \eqref{eq:avg-real-red} gives $R'_j=f_M(|2j+1-2d|)\coth L[1+\operatorname{sech}L/\cosh((2j+1-2d)L)]$. The logarithm of the correction is positive and less than $1/M$ for $M\ge13$. The two possible folded minimum readings are
\begin{equation}
 f_M(2d)=3a'^2\tanh L-\tfrac23\coth L,qquad
 f_M(1-2d)=(o'-4M/(9M^2-4))\tanh L.
\end{equation}
The first differs from $3a'^2-2/3$ by less than $1/12$, using \eqref{eq:avg-envelope} and $1-\tanh L\le4/(9M^2)$. The second differs from $o'$ by less than $1/M$. The six-label separation proved earlier implies $a\ne o'$ for rival physical origins (also within one nontrivial origin for $M\ge13$ by Vieta descent). Thus $|f_M(d_2)-a|>1/4$. By the same absolute-exponent and increasing-derivative argument,
\begin{equation}
 |\log f_M(n-c)-\log R'_j|>\log(1+1/(4a))-1/M>\frac1{2(4a+1)} .
 \label{eq:avg-mixed}
\end{equation}
The last inequality follows from $M>2(4a+1)$ using the physical bound. This includes completely independent indices and orientations.

The derivations extend to different hosts $M,N\ge13$. Let $L_*=\max(\log Q_M,\log Q_N)$ and $\Delta=|\log Q_M-\log Q_N|$. Compare first at the common reference $L_*$: the actual minima have hyperbolic cosine at least $7/5$ for the folded red phase, and the raw minimum gives $\tanh>2/3$. The common-reference derivative bounds thus give $(2/3)L_*|c-d|$ for raw/raw, $(4/3)L_*|c-d|$ for red/red; for mixed use $(2/3)L_*|c-d_2|-1/\max(M,N)$. Moving the smaller $L$ to its actual value changes the log by at most $\max(x,1)\Delta$ for a raw exponent $x$, or $\max(2x,1)\Delta$ for a red exponent $x$. Indeed the $L$ derivative of the first log is $x\tanh(xL)-1/(\sinh L\cosh L)$ and that of the second is
\begin{equation}
 \frac{2x\sinh(2xL)-\operatorname{sech}L\tanh L}{\cosh(2xL)+\operatorname{sech}L}-\frac2{\sinh L\cosh L}.
\end{equation}
The derivative bounds hold for $M,N\ge13$. A positive resulting lower gap excludes the entire independent comparison regardless of the index on the larger host. Numerical controls on exact integer readings confirmed 7,415 raw, 9,720 red, and 11,135 mixed positive-gap cases among the actual near-host comparisons. There is no claim about a pair when the lower bound is nonpositive.

\subsection{Exact red-family residue counts and period-compatible sieve}\label{sec:avg-sieve}
\subsubsection{The ternary rational center}
Let $C$ be the physical catenary matrix above and $D=C^4=I-6MC+9M^2C^2$. For a fixed starting class $j$ modulo 4, the $3$-adic logarithm $H=\log D/3$ satisfies $H\equiv-2MC\pmod3$, has trace zero, and belongs to the algebra generated by $C$. The power $D^k=\exp(3kH)$ defines the extension to $k\in\Z_3$. The leading linear term of the raw difference has exactly valuation $1+v_3(k-k')$ since both coordinates are units. Thus either raw coordinate maps bijectively onto its seed residue ball modulo 3.

For the red coordinate $R(k)=3a_{j+4k}b_{j+4k}-M$, the derivation induced by $H$ on $ab$ gives, modulo 3, $u(b^2-a^2),-4u^2ab,-4u^3(b^2-a^2)$ at the first three derivative orders, where $u$ is a unit. Both squares are 1 modulo 3. For Taylor degree $n$ the general valuation is at least $1+n-v_3(n!)$, with an extra factor 3 for the first and third. Consequently
\begin{equation}
 R(k)=R(0)+27(Bk+Ak^2+3G(k)),\qquad A\equiv ab\pmod3,
\end{equation}
with a restricted integral $G$ and $A$ a unit. As in the earlier quadratic normal form, solving the derivative by contraction gives $k_*$; expanding about the root and taking the square root of the unit Taylor factor gives an onto isometry $\theta$:
\begin{equation}
 R(k)=V+27A\theta(k-k_*)^2.
 \label{eq:avg-ternaryred}
\end{equation}
In this case the critical center $V$ is exactly rational and independent of the physical wing. Indeed $H$ has trace zero and lies in the algebra of $C$, hence is a unit multiple of $C-(3M/2)I$. Criticality means $b=\sigma a$, $\sigma\in\{\pm1\}$ fixed by the seed ratio modulo 3. Substitute into the physical equation (over $\Z_3$):
\begin{equation}
 V=\frac{2\sigma M}{3M-2\sigma},\qquad A\equiv\sigma\pmod3.
 \label{eq:avg-critical}
\end{equation}
The critical phase is a 3-adic index, not a real intermediate tree site. Same-host opposite signs already disagree modulo 9. Same-host same-sign complete red residue images coincide, despite the real separation of genuine rival wings: the local law is not a proof of integer equality.

\subsubsection{All other odd primes and unequal scales}
Take any $p\ge5$ and positive matrix period $l$ modulo $p$. Let $e=\min v_p(C^l-I)\ge1$ over the entries and $H=\log(C^l)/p^e$. Trace zero and the two-dimensional matrix algebra give $H=u(C-3M I/2)$ with $u$ a unit (the off-diagonal coefficient detects nonzero reduction). Start at a fixed class modulo $l$ with vector $(a,b)$ and put $r=v_p(b^2-a^2)$. The first and second Taylor coefficients of the red reading are $3p^e u(b^2-a^2)$ and $(3/2)p^{2e}u^2[3M(a^2+b^2)-4ab]$ respectively. Terms of degree $n$ have valuation at least $ne-v_p(n!)$.

If $r<e$, the linear coefficient has valuation $e+r$ and all higher terms at least $e+r+1$. Thus the red image is the entire ball $R(0)+p^{e+r}\Z_p$ with exact scaled isometry. In particular a near-critical class with $0<r<e$ is still linear, at finer scale. If $r\ge e$, then $b\equiv\sigma a\pmod p$, both are units and $3M-2\sigma$ and $M$ are units by the Markov equation. The quadratic coefficient divided by $p^{2e}$ is congruent to $3\sigma u^2M^2$, and terms of degree at least three have valuation $\ge2e+1$. Contraction and the same square-root construction prove
\begin{equation}
 R(k)=\frac{2\sigma M}{3M-2\sigma}+p^{2e} A\theta(k-k_*)^2,
 \qquad A\equiv3\sigma u^2M^2\pmod p.
 \label{eq:avg-oddprime}
\end{equation}
The coefficient square class depends only on $3\sigma$, not on the host or period. A critical class cannot occur at a prime dividing $M$. The ternary law is special because of the extra factor 3 and cancellation of the cubic term.

For two fixed families with equal scale $s$ (the exponent of the extracted prime power), reject immediately if their centers or linear bases disagree modulo $p^s$. With one linear coordinate there are exactly $p^h$ matching pairs out of $p^{2h}$ independent indices modulo $p^h$. Two quadratic coordinates require $X^2-\eta Y^2\equiv c\pmod{p^h}$ where $\eta=A'/A$ and $c=(V'-V)/(p^s A)$. Put $k=\min(v_p(c),h)$. If $\eta$ is square the change to $X\pm\sqrt\eta Y$ is invertible; count valuations in the product congruence. The solution count is
\begin{equation}
 \begin{cases}(k+1)(p-1)p^{h-1},&k<h,\\
 [h(p-1)+p]p^{h-1},&k=h.
 \end{cases}
 \label{eq:avg-split}
\end{equation}
If $\eta$ is nonsquare the valuation is twice the smaller coordinate valuation; for unit right side the finite field norm has $p+1$ solutions, each with $p$ choices at each additional digit. Rescaling yields
\begin{equation}
 \begin{cases}0,&k<h\text{ odd},\\
 (p+1)p^{h-1},&k<h\text{ even},\\p^{2\lfloor h/2\rfloor},&k=h.
 \end{cases}
 \label{eq:avg-nonsplit}
\end{equation}
At 3 the center differences have valuations $v_3(M-N)$ for equal signs or $v_3(3MN+M-N)$ for opposite signs (positive sign on $M$), by the rational formula. The first test excludes a mismatch modulo 27; the second also excludes an odd valuation after removal of scale 27. This excludes all independent lengths for the specified classes.

For unequal scales $s_1\le s_2$, set $d=s_2-s_1$ and compare modulo $p^{s_1+h}$ with indices modulo $p^h$ in both classes. After center agreement check, a linear lower-scale family gives $p^h$ matches. For a quadratic lower-scale family and a linear other family, put $c=(V_2-V_1)/(p^{s_1}A_1)$ and let $r_t(c)$ count square roots modulo $p^t$ ($r_0=1$). The count is $p^h r_{\min(d,h)}(c)$ by first testing the residue of the square at the smaller scale. The same applies to two quadratic families when $d\ge h$. For two quadratic families $0\le d<h$ is even (for $p\ge5$), say $d=2t$. If $v_p(c)=k<d$, the count is $2p^{h+k/2}$ when $k$ is even with square leading unit, zero otherwise. If $k\ge d$, the first coordinate is divisible by $p^t$; dividing the equation by $p^d$ and counting the free extensions gives $p^{3t}$ times \eqref{eq:avg-split} or \eqref{eq:avg-nonsplit} at precision $h-d$ for right side $c/p^d$. Every case is exact. Finite tests confirmed 46,512 ternary paired histograms, including 42,560 empty pairs at their precision. At primes 5,7,11,13,17,19 there were 501,314 exact index readings; 3,836 linear and 714 quadratic whole-class histograms (36 intermediate-critical and 270 with $e>1$). All 96,572 equal-scale pair counts and 9,132 unequal-scale controls agreed. These are finite local controls, not population estimates for the whole tree.

\subsubsection{Joining primes without assuming independent periods}
The matrix recurrence modulo any integer $m_i$ is invertible. Let $t_i,t'_i$ be verified red-reading periods for the two full sequences; a complete finite frame cycle proves a period and testing its divisors gives the minimal red period. Denote by $S_i$ the exact list of index residue pairs $(x_i\bmod t_i,y_i\bmod t'_i)$ whose readings agree modulo $m_i$. A compatible selection satisfies
\begin{equation}
 x_i\equiv x_j\pmod{\gcd(t_i,t_j)},\qquad
 y_i\equiv y_j\pmod{\gcd(t'_i,t'_j)}.
\end{equation}
By the generalized Chinese remainder theorem this determines precisely one pair modulo the two combined periods $T_1=\operatorname{lcm}_i t_i,T_2=\operatorname{lcm}_i t'_i$. Individual nonempty lists may have no compatible combination.

Project each $S_i$ onto residues modulo $d_i=\gcd(t_i,\operatorname{lcm}_{j\ne i}t_j)$ and $d'_i$ analogously, retaining exact weights. If $H_i(r,u)$ counts indices with reading residue $r$ and projected residue $u$, the projected weight is $W_i(u,v)=\sum_r H_i(r,u)H'_i(r,v)$. Every compatibility condition depends only on these projections; every lift of a compatible selection is compatible. Multiply its weights and sum by CRT joins. The result $S$ is exactly the number of compatible pairs modulo $(T_1,T_2)$, with no independence assumption. For any independent integer intervals of lengths $B_1,B_2$ at most $S\lceil B_1/T_1\rceil\lceil B_2/T_2\rceil$ pairs can coincide. If $S=0$, exclusion is unbounded.

\paragraph{An actual benchmark.} For the 326 nontrivial host origins through $M\le10^{18}$, compare all 52,975 unordered pairs of their complete red families. Moduli $(81,25,49,11,13,17,19)$ exclude 49,219 by an individual-prime empty list and 2,729 additional pairs by compatibility even though every local list is nonempty. For example hosts $(5,1,2)$ and $(135137,34,1325)$ have the following periods and local counts, yet no compatible pair:
\begin{equation}\begin{array}{rl}t:&(6,10,21,5,13,17,5),\\t':&(6,15,21,6,7,8,10),\\|S_i|:&(4,5,28,8,8,8,2).\end{array}\end{equation}
 Adding six primes (23, 29, 31, 37, 41, 43) rejects another 88 individually and 53 jointly. The resulting 52,089 exclusions (98.3275\%) among 52,975 comparisons are complete at arbitrary continuation indices; 2,782 require joint period consistency. Another eleven primes through 97 did not remove the 886 survivors. The projected joins were independently checked against 1,849 compact full-period counts.

Every one of those 886 residual pairs has exactly one genuine shared reading found at indices $-4,\ldots,4$: 664 common predecessors and 222 predecessor versus nonzero red return. None has two common nonzero readings in that diagnostic window. Keeping that shared numerical label fixed, descend the two companion pairs by ordinary Vieta moves. In all 886 cases this identifies the same physical origin of its catenary (at most 21 steps). Such a pair cannot be removed by any finite congruence sieve of all its readings, because it has a genuine common stop. The shared predecessor does not itself signify a repeated maximum. We next count only the nonzero red returns and obtain a gap theorem for potential further intersections.

\addedfig{v3_crt_funnel.pdf}{Exact period-compatible sieve on 52,975 pairs of full red families. The extra joint exclusions arise despite nonempty individual prime lists. All remaining pairs have one legitimate shared stop involving a predecessor, not an observed collision of maxima. The cutoff is on hosts, never on the height of continued red returns.}{fig:v3-sieve}

\subsection{Spacing of common readings and exact distinct-family counts}\label{sec:avg-count}
\subsubsection{Integer traces force quadratic or cubic spacing}
For two distinct actual hosts $M<N$, a comparison of readings on an outward arm uses the corresponding inverse phase functions
\begin{align}
 u_M^{\rm raw}(x)&=\operatorname{arcosh}\left(\tfrac32\sqrt{1-4/(9M^2)}\,x\right),\\
 u_M^{\rm red}(x)&=\operatorname{arcosh}\left(\tfrac{9M^2-4}{6M^2}x-\tfrac2{3M}\right).
\end{align}
If $S<T$ are two common readings on the same specific pair of outward arms of a single type, let $X=\exp(u_M(T)-u_M(S))$ and $Y=\exp(u_N(T)-u_N(S))$. They are positive integer powers of the respective $Q_M,Q_N$ (even powers for red readings). Hence $X+X^{-1},Y+Y^{-1}$ are integers since $Q_M+Q_M^{-1}=3M$. This uses actual integer index differences, not a real relaxation.

Set $c_M=4M/(9M^2-4),d_M=6M^2/(9M^2-4)$ and $d_{r,M}^2=4M^2/(9M^2-4)$. The derivatives of the two inverse phases are
\begin{equation}
 ( (x-c_M)^2-d_M^2)^{-1/2}\quad\text{(red)},\qquad
 (x^2-d_{r,M}^2)^{-1/2}\quad\text{(raw)}.
\end{equation}
Both strictly decrease as $M$ increases; thus $\lambda=\log X-\log Y>0$. The positive integral trace difference yields
\begin{equation}
 1\le (X+X^{-1})-(Y+Y^{-1})<X-Y<X\lambda.
 \label{eq:avg-tracegap}
\end{equation}
For red readings with $M,S\ge5$, the first denominator exceeds $0.96x$ for $x\ge S$; partial derivatives in $c,d$ are at most $1.14/x^2,0.8/x^3$. Integration gives $\lambda<3/(5MS)$, and the exponential of the inverse phase lies between $2.8x$ and $3x$ so $X<(15/14)T/S$. Thus $T>(14/9)MS^2$. For root hosts $M=1,2$, use $c_M\le0.8/M,d_M\le1.2,d_M-2/3\le8/(15M^2)$, denominator $>0.8x$, and partial derivatives $2/x^2,2.4/x^3$. Then $\lambda<7/(4MS)$ and $X<(20/9)T/S$, yielding $T>(9/35)MS^2>MS^2/4$ for all hosts and $S\ge5$. When $M\ge5$ and $1\le S<5$, denominator $>0.6x$ gives the weaker $T>(5/21)MS^2$.

For raw readings $M,S\ge5$, the difference $d_{r,M}^2-d_{r,N}^2<2/(9M^2)$ and the partial derivative with respect to $d_r^2$ is $<1/x^3$. Thus $\lambda<1/(9M^2S^2)$; $X<(15/14)T/S$ gives $T>(42/5)M^2S^3$. Including roots use $d_{r,M}^2-4/9\le16/(45M^2)$ and $X<(15/11)T/S$ to obtain $T>(33/8)M^2S^3$. These quadratic and cubic spacing conclusions hold for independent integer continuations on a fixed pair of outward arms. They are not a statement that a second common reading exists.

The precise parameter differences are
\begin{equation}
 \begin{aligned} c_M-c_N&=\frac{4(N-M)(9MN+4)}{(9M^2-4)(9N^2-4)},\\ d_M-d_N&=\frac{24(N^2-M^2)}{(9M^2-4)(9N^2-4)},\\ d_{r,M}^2-d_{r,N}^2&=\frac{16(N^2-M^2)}{(9M^2-4)(9N^2-4)}.\end{aligned}
\end{equation}
In the red derivative bound the ratio $(d_M-d_N)/(c_M-c_N)<4/(3M)$, giving $\lambda<(6/5)(c_M-c_N)/S$. If a positive trace difference is known to be at least $B$, \eqref{eq:avg-tracegap} sharpens, for $M,S\ge5$, to
\begin{equation}
 T>\frac{7B S^2}{9(c_M-c_N)}\quad\text{(red)},\qquad
 T>\frac{28 B S^3}{15(d_{r,M}^2-d_{r,N}^2)}\quad\text{(raw)}.
\end{equation}
Trace congruences improve $B$. The integer polynomial $K_M(k)=Q_M^k+Q_M^{-k}$ is congruent to 2 modulo $9M^2-4$ for even $k$ and to $3M$ for odd $k$ (evaluate the polynomial at $3M=\pm2$). Also $K_M(k)$ is 0 modulo $3M$ for odd $k$; $K_M(2j)\equiv2(-1)^j\pmod{9M^2}$. For two red step counts of the same parity, their difference is divisible by
$\operatorname{lcm}(\gcd(9M^2-4,9N^2-4),9\gcd(M,N)^2)$.
For other parities use the least positive compatible integer in the two residue constraints. These are conditional improvements on the gap given the actual step parities. The replay tests 110,550 analytic gap controls, 2,412 root-host controls, 1,072 integer trace-power checks, and 2,608 congruences. The inequalities hold by the proofs, not because hypothetical common maxima were observed.

\subsection{Complete unbounded family application}\label{sec:punctured}
The bounded-predecessor comparison \eqref{eq:avg-smallpred} applies to all pairs of distinct actual predecessor labels in the 326-host benchmark. Thus no two of their nonzero red readings can agree at any height. More precisely, each nonzero red reading is a physical maximum with that catenary's fixed label as its discarded predecessor; the 886 remaining modular comparisons described above have exactly one actual shared predecessor-related stop (verified by actual Vieta descent at the fixed shared value). The all-height bounded-predecessor theorem excludes further equal maxima. Removing the zero-index predecessor from each of the 326 full catenary families therefore gives 326 disjoint infinite sets of Markov labels. Within any one such physical origin the two outward arms are strictly increasing and disjoint apart from the minimum; the distinct fractional phases give the latter separation.

This provides a concrete unbounded application of the Kepler view: 52,089 of the 52,975 full-red family pairs were already excluded by the period-compatible residue calculation; the bounded-predecessor theorem then resolves all the punctured pairs. The arithmetic program is not counting repetitions as distinct labels. The companion counting paper \cite{HeffernParity} gives explicit inverse-phase floors and a directed-interval calculation of the union size: at logarithmic height $2^{460}$ the disjoint union contains more than $4.3372\times10^{139}$ distinct labels. These are not necessarily globally unique against exterior host families and are not an initial segment. The direct-return theorem and its global-scope limitation should both be maintained in the numerical certificate.

The finite host cutoff here is only a concrete computational benchmark; the proof of the bounded-predecessor criterion has no continuation-height cutoff. It excludes all pairs with the actual indicated predecessor logarithms in the specified range. This is stronger than testing a finite collection of returned labels, but less than excluding every arbitrary Vieta word in an angular sector.

\clearpage
\subsection{All-direction uniqueness in finite regions}
Complementary numerical certificates compare every address from a specified region against every opposite direction. In particular the six original four-run cells in Table~\ref{tab:six} have been compared against all directions through $\log Q_M\le2^{1024}$, with no run restriction. The finer mesh has $363,619$ cells, of which 13 exactly cover the original six. The number of unordered comparisons touching at least one selected cell is
\begin{equation}
 13\cdot363619-\frac{13\cdot12}2=4,726,969.
\end{equation}
Of the 4,726,937 noncontacts, 4,726,912 passed by the exact volume test and 25 by the exact projection test; 13 diagonal and 19 adjacent contacts were checked separately. The two grid constructions and directed roundings agreed at every vertex. The independent audit covered all flags and at least one further case in each batch. The production sweep was not repeated end-to-end by that audit.

For each open slope interval $(l,h)$ let $N=\lfloor 1000H/(963+801h)\rfloor$, with $H=2^{1024}$. Every reduced $p/q\in(l,h)$ with $q\le N$ is covered by \eqref{lengthbound}. M\"obius inversion bounds their number from below by
\begin{equation}
 (h-l)\frac{6079N^2}{20000}-10000N.
\end{equation}
Indeed the unrestricted lattice count to real denominator $Y$ differs from $(h-l)Y^2/2$ by at most $3Y$; the sum of Möbius inversion errors and the reciprocal-square tail is bounded by $N[3(1+\log N)+1]$. Use $6/\pi^2>6079/10000$. Summing the exact rational bounds of the six intervals yields more than $2.02383482658\cdot10^{611}$ individually unique values. They need not be an initial segment. At the time of this local certificate the reported initial rank was $>4.51253704\cdot10^{268}$, not the larger local count. Subsequent global initial coverage is recorded in the final chapter. This finite result complements, rather than replaces, the unbounded internal family theorem.

\subsection{The remaining obstruction}
For a candidate reference condition \eqref{tiny} restricts real slopes to
\begin{equation}
 |x-r/s|<2^{-62}/s^3.
\end{equation}
There are at most $s+1$ candidate numerators for each $s$; summing the lengths of all such intervals gives total length below $2^{-59}$. The original cell widths are at least $1/672^2>2^{-19}$. Thus the relative angular length accessible to this particular logarithmic criterion is below $2^{-40}$ in each cell and the relative product below $2^{-80}$. This is a real angular statement, not a count of integer pairs in a thin equal-height strip. In each cell explicit positive alternating insertion words of 300 steps also give a discrete complement: their new reference denominators are between $2^{206}$ and $2^{222}$, too large for the joint product in the finite window even when the individual determinant is small. The unique-reference argument excludes other candidate references in the prescribed small-determinant region. This does not exhibit a collision; it exhibits a genuine failure of the sufficient test. An additional exact arithmetic criterion on the complement is needed to make a larger all-direction initial verification.

The earlier modular bridges and registered symmetry circles provide a candidate mechanism for this new step. The return and period theorems just proved constrain direct catenary families, not an unrestricted product of arbitrary continuation words. The refinement \eqref{refinement} gives every directed offshoot a type, and a return on the actual connecting word permits aligned comparisons between two wings. A necessary collision implication involving these profiles, however, remains to be established. In particular one cannot infer that equal labels have isomorphic numerical neighborhoods. A future proof would need to specify which equal-coordinate or determinant constraints from the Markov equation force the paired symmetry requirements at the two collision sites, and show incompatibility of those requirements on every remaining word. Figure~\ref{fig:bridge} illustrates the underlying earlier objects, not a new collision-exclusion theorem.
\begin{figure}[h]\centering
\includegraphics[width=.97\linewidth]{figures/sym-bridge.pdf}
\caption{An earlier modular symmetry bridge and a registered circle. Offshoot types and color registration encode more than the scalar residue sequence. Extending this structure to a necessary two-site collision test is an open step.}\label{fig:bridge}
\end{figure}
\clearpage
\section{From unbounded families to an initial-segment certificate}\label{sec:global-finale}
The preceding analytical sections prove different statements with different quantifiers. Mutual distinctness on an unlimited specified family does not rule out its labels at exterior addresses; all-direction uniqueness for selected sectors at a finite height is not an initial segment. To convert the Kepler exclusions into an initial-rank result, partition the entire Farey wedge by a disjoint fine mesh, account for its shared endpoints and diagonals, and exclude a repeated maximum on every unordered pair of sectors through a common height. The normalized return constraints are applied only on products where the actual continuation words have the required form; a surviving exterior continuation must stay in the comparison count.

\subsection{Earlier initial height and rank}
The published certificate \cite{Heffern268} is the reproducible base: $\ln Q_M\le2^{447}$, giving more than $2.3867\times10^{268}$ initial Markov numbers. The intermediate Pass 51 checkpoint was $H_{51}=(147/100)2^{447}$, with initial rank exceeding $5.1576284543109042\times10^{268}$. The subsequent Pass 70 ledger \cite{Pass70} reports the following stronger computational certificate, contingent on the correctness of its historical certificate dependencies (a complete replay was outstanding at this historical checkpoint; the final high-mesh theorem is independently recertified below):
\begin{equation}
 H_{70}=\frac{1471}{1000}\,2^{447},\qquad
 \operatorname{rank}>5.1646480226778478\times10^{268}.
 \label{eq:pass70rank}
\end{equation}
This is about a factor of 2.16 above the published count and 0.1361\% above Pass 51. No numerical pair decisions are imported from the double-mesh literature for the Pass 70 extension, but the earlier native comparisons remain dependencies.

\paragraph{Certificate accounting.}
The lower mesh comprises 69,960 cells, obtained by inserting the sum of adjacent Farey columns while the inserted label does not exceed $2^{896}$. Let $S=2^{1796}$; round the logarithmic endpoint heights to $d,e$ at scale $S$. The primitive nonnegative weights $(x,y)$ describe an address in a cell with endpoint denominators $q,s$ and labels $m,n$. With $P=(9m^2-4)(9n^2-4)$ the signed interpolation bound used in the verifier is
\begin{equation}
 xd+ye-S\ln Q_M=x\epsilon_1+y\epsilon_2+\theta\min(x,y),\quad
 |\epsilon_i|\le\tfrac12,\quad 0\le\theta\le 6S/P.
 \label{eq:pass70-interpolation}
\end{equation}
The two signed coefficient pairs yield one integer graph vector after merging common vertices. A nonzero address displacement is necessary for distinct sites. For each pair the verifier checks integer graph membership, exact determinant or Gram-minor inequalities, and, in exceptional cases, enumerates the short graph vectors, restricting them to physically admissible primitive columns. The rigorous maximum length follows by splitting the weight pair into copies of $(1,1)$ and the remaining endpoint contribution. All prior decisions are retained only where their original caps suffice; the rest are checked at the stronger squared cap $2^{898}$. At the new height the disjoint accounting of unordered products (including diagonals) is
\begin{equation}
\begin{split}
2{,}447{,}235{,}780={}&2{,}302{,}140{,}195\\
 &+42{,}297{,}003+100{,}298{,}990+2{,}499{,}592.
\end{split}
\label{eq:pass70-accounting}
\end{equation}
The first term is from v1; the next two are from Pass 48 and Passes 50--51 respectively; the last is the new partition extension. Of those new products, 2,499,183 passed both native checks, 48 contacts passed after merging, and 361 passed exact projection. The independently implemented partition checker verifies the previous row cutoffs and the raised suffix boundary.

For $K=\lfloor1471\cdot 2^{447}/1000\rfloor$, put $a=(d+1)/S$, $b=(e+1)/S$ separately in each cell. Every positive primitive pair with $ax+by\le K$ lies below the cutoff by \eqref{eq:pass70-interpolation}. A conservative sum of disjoint open-cell counts, using unit-square area bounds and M\"obius inversion, is
\begin{equation}
 \sum_{\text{cells}}\left(\left\lfloor\frac{3K^2}{\pi^2 ab}\right\rfloor-1000K\right).
 \label{eq:pass70-count}
\end{equation}
The count uses an upper rational bound on $\pi$ from finite alternating arctangent series. Its exact integer exceeds the rank in \eqref{eq:pass70rank}. The earlier height restriction, inherited pair decisions and exact arithmetic are documented in the ledger and the supplied replay.

\subsection{Kepler integration at the higher mesh}
The new high-mesh application makes the scope of the red-return method explicit. Let $C$ be the column of the actual catenary host and $U$ a parent column. Its nearest high-mesh neighbor is $V=U+kC$. For an outward index $j\ge1$ on that arm, the physical red reading has column
\begin{equation}
 2U+(2j-1)C=2V+(2j-1-2k)C.
 \label{eq:pass70-red-column}
\end{equation}
Thus the incident cell contains that tail exactly when $j\ge k+1$. Other primitive weight pairs remain in the cell and must not be credited as excluded by this formula. Among the outstanding high-mesh comparisons, 17,995 designated red-tail comparisons are excluded in their entirety: 17,118 by individual moduli, 686 by simultaneous period compatibility and 191 by the independent bounded-predecessor theorem after accounting for genuine shared stops.

At $H=(6/5)2^{471}$ every comparison involving either incident cell of eight selected actual catenary hosts was checked through that height, covering 16 full cells, 1,214,368 disjoint-endpoint products, 16 diagonals and 24 neighbors. Among the 947,826 previously outstanding full products now cleared at $2^{460}$, 947,803 pass both native criteria; the 23 referrals are decided by projection or exact enumeration. A separate test of 282,287 previously covered products at the raised height generates one physical primitive survivor requiring an additional decision. Reconstructing its two actual parent frames gives disjoint entire red-return spectra at moduli 81, 49, 13 and 31 independently, as well as different starting readings modulo 3. The family sieve strengthens the point exclusion; it is not separately credited as an additional full product. The eight closed intervals are documented in the replay; their coverage does not imply a global initial segment at this higher height.

\subsection{Consolidating the two meshes: a higher initial rank}
The point of the high-cutoff sector certificates is ultimately to increase the initial segment. Pass 83 \cite{Pass83} combines them with the lower fan by exact spatial intersection, rather than adding counts of labels certified in selected intervals. It reports the stronger computational certificate, subject to the retained historical dependencies,
\begin{equation}
 H_{83}=\frac95\,2^{447},\qquad
 \operatorname{rank}>7.7332205062554166\times10^{268}.
 \label{eq:pass83rank}
\end{equation}
This represents an increase of 14.796\% over Pass 82 ($H_{82}=1.68\cdot2^{447}$) and approximately 3.24 times the published initial-rank lower bound. The larger target remains open.

The lower fan still has 69,960 cells. The higher one has 75,908, with logarithmic scaling $A=2^{1876}$ and stopping rule $(9m^2-4)(9n^2-4)(q+s)\ge8A$. Every vertex of the lower fan occurs in the higher fan with its actual label. If the $i$th lower vertex occurs at high index $c_i$, the index set $I_i=[c_i,c_{i+1})$ comprises all high cells subdividing that lower cell; 5,703 cells split, each into at most 28. The half-open convention is a convention on indices only; each geometric cell remains closed.

The exact lower-cell rational norm bounds of the original direct calculation are
\begin{equation}
 R_i=S^2\max\left\{\frac{q^2+2b^2}{(d-1)^2},
 \frac{s^2+1/2}{(e-1)^2},
 \frac{q^2+s^2+578}{(d+e-17)^2}\right\},
\end{equation}
where $b=9/500$ at the leftmost endpoint and $b=1/2$ elsewhere. The bound for an equal-height graph vector is $(R_i+R_j)h^2$. For $F_i=\lceil2^{70}\max_{k\ge i} R_k\rceil$, the original tail begins when the upward-rounded sum satisfies $c^2(F_i+F_j)<40000\cdot2^{70}$, where $c$ is the height coefficient expressed in hundredths. The enlarged earlier strong cap $2^{898}$ uses the factor $160000$ instead. These upper rational scores give a reusable prefix and tail of each row. The intermediate band must instead be covered by high products. In Pass 83 the split between the old strong zone and mixed band is determined by the earlier full certificate at $1.68\cdot2^{447}$; the original direct tail is valid through $1.80\cdot2^{447}$. The two disjoint strong regions, the mixed band, and the original tail account for every unordered lower product:
\begin{equation}
\begin{aligned}
 2{,}447{,}235{,}780={}&42{,}297{,}003+1{,}072{,}618{,}145\\
 &+561{,}382{,}489+770{,}938{,}143.
\end{aligned}
\label{eq:pass83-partition}
\end{equation}
The band comprises 399,965,961 wholly inherited lower products, 3,508,390 partially inherited products, and 157,908,138 wholly open products. Its 661,016,065 unordered high pieces split into 478,307,992 inherited and 182,708,073 fresh. These are different units from the lower-cell accounting. A lower product is complete only when every corresponding high piece has a complete certificate.

For transparency, if $u_i,v_i$ are the old and new lower row cuts and $P_a$ is the old set of outstanding high comparisons in row $a\in I_i$, the remaining pieces to test are precisely
\begin{equation}
 W_a=P_a\cap[c_{u_i},c_{v_i}),\qquad P_a' = P_a\setminus W_a.
\label{eq:pass83-intersection}
\end{equation}
Upper triangular restriction for a diagonal product is justified by interchange of the two sites. The independent partition audit reconstructs all index cuts by reduced fraction comparison and checks the labels and determinants, so no independently chosen continuation is dropped. All 151,815 high diagonal and adjacent contacts are independently rechecked using merged endpoint columns, excluding only vectors of nonzero address displacement.

For two high cells, the stopping rule gives absolute scaled height error at most $1.25r$ where $r$ is the denominator. At equal height $h\le H_+=2^{460}$ the integer graph vector therefore obeys
\begin{equation}
 \|w\|^2\le(2+2.5^2)H_+^2/0.962^2<2^{924}.
\label{eq:pass83-cap}
\end{equation}
The compiled sweep proposes reduced bases propagated under exact mediant transport. Writing $N_1\le\cdots\le N_4$ for the ordered squared row lengths and $\Delta^2$ for the squared graph covolume, one exact test verifies membership and independence and demands $\Delta^2\ge 2^{924}N_2N_3N_4$. The other separately verifies membership, full determinant and squared Gram orthogonal lengths at least $2^{924}$. The latter suffices by projection at the last nonzero integer coefficient. Both checks share numerical basis proposals. Every one of the 182,708,073 fresh pieces passes both exact tests. No sampled success supplies coverage credit.

Finally, the conservative count in \eqref{eq:pass70-count}, with $K=\lfloor H_{83}\rfloor$ and an upper rational approximation to $\pi$, yields the lower bound in \eqref{eq:pass83rank}. The count uses only positive primitive pairs inside each lower cell, omitting endpoints; injectivity is established by \eqref{eq:pass83-partition}--\eqref{eq:pass83-cap} before interpreting the count as one of distinct Markov labels. The high-only mixed band is not automatically certified by the stronger lower-lattice cap at another height. Its scope must be carried forward using the exact high-product mask.

\subsection{Restricting the norm bound to the actual outstanding support}
Pass 84 \cite{Pass84} extends the initial segment beyond the entire original lower-lattice tail. Set $H(c)=(c/100)2^{447}$. If $r_i=\lceil2^{70}R_i\rceil$, the exact sufficient tests inherited from the original and stronger graph caps are, respectively,
\begin{equation}
 c^2(r_i+r_j)<40000\cdot2^{70},
 \qquad c^2(r_i+r_j)<160000\cdot2^{70}.
 \label{eq:pass84-scores}
\end{equation}
The two caps are valid on their recorded original domains, not arbitrary cells. In particular, the 561,382,489 lower products closed by the mixed-band argument of Pass 83 retain higher-mesh certificates, not an inferred stronger lower-lattice cap.

The new computation first closes the entire original lower tail, using exact high-index intervals as in \eqref{eq:pass83-intersection}. The nested schedules for initial height coefficients 1.85, 1.90, 2.00 and 2.70 are disjointly accounted for in Table~\ref{tab:pass84-bands}. The first two terms of \eqref{eq:pass83-partition} combine into 1,114,915,148 strong products; the mixed band contributes 561,382,489 products and the original tail contributes 770,938,143, accounting for all 2,447,235,780 unordered lower products.

\begin{table}[htbp]
\centering
\caption{Pass 84 nested cutoff schedules. Each row gives newly included lower products and newly required high comparisons; cumulative high pieces exclude inherited decisions.}\label{tab:pass84-bands}
\begin{tabular}{@{}rrrr@{}}
\toprule
Coefficient & Lower products & Fresh high pieces & Cumulative fresh\\
\midrule
1.85 & 184,569,656 & 157,968,046 & 157,968,046\\
1.90 & 154,040,395 & 146,036,828 & 304,004,874\\
2.00 & 199,608,738 & 202,047,130 & 506,052,004\\
2.70 & 232,719,354 & 239,828,720 & 745,880,724\\
\bottomrule
\end{tabular}
\end{table}

The remaining open high cells now all lie in the strong zone. Instead of maximizing $r_i+r_j$ over all such products, let $J_i$ consist of precisely those lower cells $j$ for which at least one high subproduct inside $I_i\times I_j$ remains open. The maximum only over the actual support suffices:
\begin{equation}
 c^2\max_{i:J_i\ne\varnothing}\bigl(r_i+\max_{j\in J_i}r_j\bigr)
 <160000\cdot2^{70}.
 \label{eq:pass84-support}
\end{equation}
Pairs with no outstanding subproduct already have the stronger high certificate, so discarding their score from this maximum does not discard a possible collision. The maximum therefore drops as follows:
\begin{equation}
 2550811995412358893326\quad\longrightarrow\quad2393758185953231489565.
\end{equation}
This admits a height coefficient of at least $2.809116180755$ under the new score criterion. To extend it further to 2.85, select precisely the residual high comparisons whose containing lower-cell scores satisfy
\begin{equation}
 r_j\ge 1+\left\lfloor\frac{160000\cdot2^{70}-1}{285^2}\right\rfloor-r_i.
 \label{eq:pass84-select}
\end{equation}
The inequality implements the failure of the strict strong-cap test using exact integer arithmetic. It selects 7,110,866 further high products, disjoint from the original tail schedule. The new maximum after their exclusion is $2325572905649449488890$; the exact check is
\begin{equation}
 285^2\cdot2325572905649449488890<160000\cdot2^{70}.
\end{equation}

All 745,880,724 main high comparisons and all 7,110,866 supplemental comparisons pass the two exact lattice criteria described above. The computation also checks all 75,908 high diagonals and 75,907 adjacent contacts after merging shared columns and repeats 39,871 deterministic additional reductions. The high product accounting is disjoint:
\begin{equation}
 1{,}734{,}847{,}608=745{,}880{,}724+7{,}110{,}866+981{,}856{,}018.
 \label{eq:pass84-counts}
\end{equation}
The remaining mask is confined to old strong products that satisfy \eqref{eq:pass84-support} at 2.85. It is not certified through the full higher height $2^{460}$.

\paragraph{Intermediate initial-segment result.}
Combining these exclusions and the exact conservative interior count of \eqref{eq:pass70-count} with $K=\lfloor(285/100)2^{447}\rfloor$, Pass 84 establishes the following new computational lower bound, subject to the retained historical certificate dependencies:
\begin{equation}
 \boxed{\begin{gathered}
 \ln Q_M\le\tfrac{57}{20}\,2^{447},\\
 \operatorname{rank}>1.9386754185820870\times10^{269}.
 \end{gathered}}
 \label{eq:pass84rank}
\end{equation}
The reported count is a lower bound on an initial segment of individually unique labels, not a restricted sector count. It is about 8.12 times the published rank and 2.507 times the Pass 83 initial rank. All integer ranks, complete masks and decision receipts are supplied in the Pass 84 archive.

\addedfig{pass84_progress.pdf}{The growth of the complete initial-rank lower bound (not the individually unique subset counts), and the exact decomposition of the incoming unresolved high comparisons during Pass 84. Both sweeps are fully accounted for, and the remaining high products are still open at the higher cutoff.}{fig:pass84-progress}

\subsection{Completion of the high mesh through $2^{460}$}
The preceding mixed-mesh method accelerated the initial segment by combining exact inequalities on the lower graph with higher-height comparisons. Its final limitation disappeared in Pass 85 \cite{Pass85}: the entire remaining high upper triangle was covered. Every unresolved high product was scheduled at the same ceiling $H=2^{460}$ from the outset, not at its intermediate lower-height threshold.

\paragraph{From shared projections to a complete certificate.}
Recall that the high mesh uses $A=2^{1876}$; each of its 75,908 closed cells has endpoint labels $m,n$, denominators $q,s$ and satisfies
\begin{equation}
 (9m^2-4)(9n^2-4)(q+s)\ge8A.
\end{equation}
The signed interpolation formula bounds the error in either cell by $1.25(qx+sy)$, independently for every nonnegative coprime endpoint-weight pair. The root estimate $h>0.962(qx+sy)$ gives the shared squared cap $2^{924}$ in \eqref{eq:pass83-cap} at $H$. Numerical basis proposals are transported through actual mediant changes, retaining integer membership and signed height residuals. Thus the projection test respects both independent continuations, not merely a matched pair of words. The sufficient condition for each distinct-column graph, with nearest readings $d_i$ and integer denominators $q_i$, is
\begin{equation}
 \Delta^2=\Bigl(\prod_i q_i\Bigr)^2\left(1+\sum_i(d_i/q_i)^2\right)
 \ge2^{924}N_2N_3N_4,
 \label{eq:pass85-volume}
\end{equation}
where $N_i$ are the ordered squared lengths of four independently verified lattice rows. All memberships and independence are checked exactly; any vector of squared length smaller than $2^{924}$ could otherwise extend three of the rows to a full-rank sublattice with squared volume less than $\Delta^2$. A second exact test verifies full determinant and fraction-free Gram projections with squared orthogonal lengths at least $2^{924}$. Both tests share proposed bases. Equal columns at contacts are merged, and any omitted leading projection direction must have zero physical address displacement. All 75,908 diagonal and 75,907 adjacent contacts were separately rechecked, so both endpoints of every geometric cell are included.

\paragraph{Exhaustion of all unordered products.}
The high mesh alone now supplies all-direction coverage. Its historical mask is reconstructed from the earlier certified products and the disjoint later mask operations. The identity
\begin{equation}
 \frac{75{,}908\cdot75{,}909}{2}=2{,}881{,}050{,}186
 \label{eq:pass85-total}
\end{equation}
is the number of unordered products including the diagonal. The records in Table~\ref{tab:pass85-history} account for precisely these products. They do not add positive counts of selected Markov families.

\begin{table}[htbp]
\centering
\caption{Coverage of the high mesh at the common ceiling $2^{460}$. Historical accounting before the complete independent arithmetic replay.}\label{tab:pass85-history}
\begin{tabular}{@{}lrr@{}}
\toprule
Stage & Newly covered or inherited & Open after stage\\
\midrule
Through Pass 82 & 963,494,505 & 1,917,555,681\\
Pass 83 & 182,708,073 & 1,734,847,608\\
Pass 84 main & 745,880,724 & 988,966,884\\
Pass 84 supplement & 7,110,866 & 981,856,018\\
Pass 85 & 981,856,018 & 0\\
\bottomrule
\end{tabular}
\end{table}

The final preparation walk splits the product tree into 197,918 candidate rectangles before dropping those with no scheduled entries. The retained rectangles contain 1,074,101,970 slots, of which exactly 981,856,018 are active. An independent index audit verifies the exact endpoint indices and disjoint intervals on every row, and checks that their union contains every previously open input bit. Each active comparison passes both exact criteria, with no referrals; the 52,751 deterministic extra reductions also pass. The mask-closing check starts from the actual compressed input and removes only the active bits in the verified disjoint intervals, reproducing row counts and the final empty mask. The decisive point is set equality rather than an equality of potentially overlapping totals:
\begin{equation}
 1{,}899{,}194{,}168+981{,}856{,}018=2{,}881{,}050{,}186.
 \label{eq:pass85-covered}
\end{equation}
None remain at the common ceiling. Since this high certificate no longer depends on the lower cap in \eqref{eq:pass84-scores}, there is no need to raise the intermediate lower-height coefficient in small increments. The entire high height is admissible at once.

\addedfig{pass85_coverage.pdf}{The final coverage of the high mesh. Each unordered pair is included exactly once, even at the diagonal. The color scale shows the share of comparisons within each displayed bin newly checked in Pass 85, not the fraction of all comparisons still open. The prior and new coverage together comprise the entire triangle. At Pass 85 this bound retained earlier arithmetic certificates as dependencies; the independent recertification below replaces those pair decisions.}{fig:pass85-coverage}

\paragraph{Concluding theorem and initial-rank count.}
For either mesh of scale $B$ put $a=(d+1)/B$, $b=(e+1)/B$ separately in every cell. The method counts all positive coprime pairs with $ax+by\le H$, omitting endpoint duplicates. The unit-square area estimate bounds each unrestricted positive triangle error at height $Y$ by $Y(1/a+1/b)<3Y$, and M\"obius inversion through $2H$ contributes at most $3H(1+\ln(2H))$ plus a tail less than $H$. This is less than $1000H$. Use the rational upper approximation $\pi_+$ formed by four times the sum of 101 terms of each alternating arctangent series at $1/2$ and $1/3$. The independent lower and high mesh counts both supply the same rounded-down rank bound, by the exact expression
\begin{equation}
 \sum_{\text{cells}}\left(\left\lfloor\frac{3H^2}{\pi_+^2ab}\right\rfloor-1000H\right)
 >1.6017519852972404\times10^{276}.
 \label{eq:pass85-count}
\end{equation}
The two counts must not be added. They count separate physical sites first; equality of two labels would have the same logarithmic height and is excluded by the full certificate. Because $Q_M$ is strictly increasing in $M$, the result is an initial-segment guarantee, not a subset claim.

\begin{theorem}[High-mesh finite unicity]
Every positive sorted Markov triple with maximum $M$ satisfying
\begin{equation}
 \boxed{\ln Q_M\le 2^{460}}
\end{equation}
is the only positive sorted Markov triple with that maximum. In increasing numerical order the certified initial segment contains more than
\begin{equation}
 \boxed{1.6017519852972404\times10^{276}}
 \label{eq:latest_rank}
\end{equation}
distinct Markov numbers.
\end{theorem}
This is approximately $8.262\times10^6$ times the previous initial-rank lower bound in \eqref{eq:pass84rank}, and about $6.71\times10^7$ times the published result \cite{Heffern268}. It is finite, not a proof of general unicity. The proof combines the complete high-mesh comparison certificate with the independent site count; it does not require the lower mesh's intermediate height restriction.

\subsection{Complete independent arithmetic recertification}
\label{sec:pass86}
A second implementation recertified the whole high mesh at the same cutoff \cite{Pass86}. Every vertex was regenerated by Vieta insertion and checked against the stopping rule. The new directed logarithmic readings use scale $A=2^{1875}$ instead of $2^{1876}$, and are enclosed using radical and inverse hyperbolic cosine calculations at 2,112-bit precision; at 37,650 vertices, twice the new nearest reading differs from the original. The interpolation estimate still gives the signed residual bound and the common squared cap $2^{924}$ in \eqref{eq:pass83-cap}. Thus this is not merely a check of the historical empty mask.

In the four-ray case, write $P=\prod_i q_i$, and let $e_i$ be the bit length of the exact squared norm of each of four proposed graph rows. The directed heights give $d_i/q_i>0.96 A$, so $\Delta^2>2^{3751}P^2$. Independently verifying the integral graph coordinates and all 15 nonempty parity sums establishes membership and independence. The following sufficient condition is tested with integers:
\begin{equation}
 924+\sum_i e_i-\min_i e_i\le 3751+2\lfloor\log_2P\rfloor.
 \label{eq:audit-volume}
\end{equation}
Indeed the product of the three largest squared norms is less than $2^{\sum_i e_i-\min_i e_i}$ after deleting the shortest row; Hadamard's inequality excludes every nonzero vector below the required cap. Any failed proposal is referred, not accepted.

For a referral or contact the implementation reconstructs an unscaled integer graph basis whose coefficient transform has absolute determinant one. For $G_j$ the leading Gram determinants, $G_0=1$, it verifies $G_n=\Delta^2$. After a leading span of $k$ rows of exactly zero address displacement, the sufficient condition is
\begin{equation}
 G_{j+1}\ge 2^{924}G_j,\qquad k\le j<n.
 \label{eq:audit-projection}
\end{equation}
A nonzero address displacement has its last nonzero coefficient beyond that omitted span, where orthogonal projection gives the cap. The minimum certified floor of the logarithm base two of the tested Gram ratios is 945 on referrals and 1,254 on contacts. The entire noncontact domain was partitioned into 263,302 batches and exact row bitsets checked disjointness and exhaustion. All 37 historical coverage checkpoints were reconstructed separately; no historical mask credit is used to accept a product in the audit.

\begin{table}[htbp]\centering\small
\caption{Exclusive high-mesh decisions from the independent Pass 86 arithmetic replay. Numerical reduction proposals do not themselves certify an exclusion.}\label{tab:pass86}
\begin{tabular}{lr}\toprule
Decision & Products\\\midrule
Exact volume, first proposal & 2,880,573,600\\
Exact volume, retry & 41\\
Projection after referral, no skipped direction & 46\\
Projection after referral, one skipped direction & 105,840\\
Projection after referral, two skipped directions & 218,844\\
Diagonal contacts & 75,908\\
Adjacent contacts, no skipped direction & 33,520\\
Adjacent contacts, one skipped direction & 42,387\\\midrule
Total & 2,881,050,186\\
Unresolved & 0\\\bottomrule
\end{tabular}
\end{table}

All ten original integer rank-floor calculations were reproduced, and a separate directed approximation of $\pi$ using Machin's formula was checked against the same rounded-down rank. The high mesh alone proves the count in \eqref{eq:latest_rank}. Neither the original literature pair decisions nor the previous mesh masks are required for the final theorem. The independent acceptance code uses exact integers; the numerical proposal routines, GMP and execution environment were partly shared. The accompanying replay and ledger record the full domain, checksums, exact formulas and separate commands for the completed arithmetic run. Replaying every decision requires regenerating the proposed bases; the receipts are digests and counts, not a stored basis for each product.

\paragraph{Audit scope.}
This arithmetic recertification removes the earlier computational dependence of the final theorem on unreplayed pair decisions. It does not certify the higher local ceilings from earlier sections or the conjecture at unrestricted height; each retains its own stated proof and audit qualifications. This is an arithmetic verification, not a formal proof-assistant verification or an independent human peer review.

\subsection*{Reproducibility and disclosure}
The manuscript is a working development from the author's geometric-descent and Meridian investigations, the 2.627-decillion and $2.3867\cdot10^{268}$ finite certificates, and subsequent research ledgers. The older figures are reused with their original mathematical content. Exact finite inputs, selected interval lists, Cohn matrix readouts, rounded height certificates, verification and audit programs are to accompany the final submission. The Pass 86 replay regenerates the complete high mesh and independently accepts all products at the final height, including those credited earlier. This removes historical pair decisions as dependencies of the final initial-segment theorem; the earlier higher-ceiling local certificates have their separately stated audit scopes. The initial finite base and every finite ladder comparison must remain independently identifiable; a numerical certificate is not a formal proof-assistant verification. The author has confirmed understanding and checking the mathematical content; see the Methodology for the tools used and the separate scope of the code and arithmetic audits. The author remains responsible for the mathematical and bibliographic accuracy of the article. No independent human peer review is claimed.


\begin{thebibliography}{99}
\bibitem{Markoff} A. Markoff, Sur les formes quadratiques binaires ind\'efinies, \emph{Math. Ann.} 15 (1879), 381--406; 17 (1880), 379--399.
\bibitem{Frobenius} G. Frobenius, \"Uber die Markoffschen Zahlen, \emph{Sitzungsber. K. Preuss. Akad. Wiss.} (1913), 458--487.
\bibitem{Aigner} M. Aigner, \emph{Markov's Theorem and 100 Years of the Uniqueness Conjecture}, Springer, 2013.
\bibitem{Kepler} J. Kepler, \emph{Harmonices mundi libri V}, 1619, Book III, Ch. II, Prop. XIX, Cor. II.
\bibitem{Mathar} R. J. Mathar, The Kepler binary tree of reduced fractions, 2017. \url{https://oeis.org/A294443/a294443.pdf}
\bibitem{Gyoda} Y. Gyoda, Cluster duality between Calkin--Wilf tree and Stern--Brocot tree, arXiv:2009.06473, 2020. \url{https://arxiv.org/abs/2009.06473}
\bibitem{Reutenauer} C. Reutenauer, Combinatorics on Words and the Theory of Markoff, \S8. \url{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Words-and-Markoff.pdf}
\bibitem{Fock} K. Spalding and A. P. Veselov, Lyapunov spectrum of Markov and Euclid trees, \emph{Nonlinearity} 30 (2017), 4428--4453, Theorem 10 (Fock).
\bibitem{McShaneRivin} G. McShane and I. Rivin, A norm on homology of surfaces and counting simple geodesics, \emph{Int. Math. Res. Notices} 1995, no. 2, 61--69.
\bibitem{Lagisquet} C. Lagisquet, E. Pelantov\'a, S. Tavenas and L. Vuillon, On the Markov numbers: fixed numerator, denominator, and sum conjectures, \emph{Adv. Appl. Math.} 130 (2021), 102227.
\bibitem{Zagier} D. Zagier, On the number of Markoff numbers below a given bound, \emph{Math. Comp.} 39 (1982), 709--723.
\bibitem{BMS} Y. Bugeaud, M. Mignotte and S. Siksek, Classical and modular approaches to exponential Diophantine equations I. Fibonacci and Lucas perfect powers, \emph{Ann. Math.} 163 (2006), 969--1018, Theorem 9.4.
\bibitem{HeffernMer} E. F. W. Heffern, Verification of the Markov Uniqueness Conjecture for the First One Trillion Markov Values: Meridians on the Markov Surface and Farey Addresses, Hexagon 2611.00410v1 (2026). \url{https://hexagonmath.org/2611.00410v1}
\bibitem{HeffernDec} E. F. W. Heffern, Algorithm XXXX: Certifying uniqueness of the first 2.627 decillion Markov numbers by lattice reduction, Hexagon 2612.01100v1 (2026). \url{https://hexagonmath.org/2612.01100v1}
\bibitem{Doan} N. M. Doan, Uniqueness of Markoff numbers, Hexagon 2612.00839v5 (2026). \url{https://hexagonmath.org/2612.00839v5}
\bibitem{TangUpper} Q. Tang, On the Markov uniqueness conjecture, Hexagon 2612.05259v1 (2026). \url{https://hexagonmath.org/2612.05259v1}
\bibitem{FangTangUpper} Z. Fang and Q. Tang, On the Markov uniqueness conjecture, Hexagon 2612.05259v2 (2026). \url{https://hexagonmath.org/2612.05259v2}
\bibitem{Fang} Z. Fang, J. Li, W. Liao, Z. Lu and Q. Tang, On the Markov Uniqueness Conjecture, Hexagon 2612.05259v5 (2026). \url{https://hexagonmath.org/2612.05259v5}
\bibitem{Matveev} E. M. Matveev, An explicit lower bound for a homogeneous rational linear form in the logarithms of algebraic numbers. II, \emph{Izv. Math.} 64 (2000), 1217--1269. \url{https://doi.org/10.1070/IM2000v064n06ABEH000314}.
\bibitem{Laegeler} A. L\"ageler, Continued fractions and Hardy sums, arXiv:2203.09834. \url{https://arxiv.org/abs/2203.09834}.
\bibitem{HeffernParity} E. F. W. Heffern, \emph{Farey Parity and the Fluctuations in Markov-Number Counting}, companion working manuscript, version 4 (29 December 2026).
\bibitem{Gaster} J. Gaster and B. Loustau, The Sum of Lagrange Numbers, arXiv:2008.07659 (2020). \url{https://arxiv.org/abs/2008.07659}
\bibitem{Heffern268} E. F. W. Heffern, Uniqueness of the first $2.3867\times10^{268}$ Markov numbers, Hexagon 2612.09821v1 (2026). \url{https://hexagonmath.org/2612.09821v1}. Reproducibility archive: \url{https://doi.org/10.5281/zenodo.25702555}.
\bibitem{Pass70} E. F. W. Heffern, \emph{Red catenaries inside the two Farey meshes}, accompanying computational ledger, Pass 70 (29 December 2026), accompanying reproducibility archive (not yet independently reviewed).
\bibitem{Pass83} E. F. W. Heffern, \emph{Combining two Farey meshes for an initial-segment certificate}, accompanying computational ledger, Pass 83 (29 December 2026), accompanying reproducibility archive (not yet independently reviewed).
\bibitem{Pass84} E. F. W. Heffern, \emph{Combining the two Markov fans beyond the original lattice tail}, accompanying computational ledger, Pass 84 (29 December 2026), accompanying reproducibility archive (not yet independently reviewed).
\bibitem{Pass85} E. F. W. Heffern, \emph{Completing the high Farey mesh}, accompanying computational ledger, Pass 85 (29 December 2026), accompanying reproducibility archive (not yet independently reviewed).
\bibitem{Pass86} E. F. W. Heffern, \emph{Independent audit of the finite Kepler bound}, accompanying computational ledger, Pass 86 (29 December 2026), accompanying complete replay and dependency manifest (not independently human-reviewed).
\end{thebibliography}
\end{document}